\documentclass[11pt,letterpaper,oneside]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{newtxtext,newtxmath}
\usepackage{booktabs,adjustbox,graphicx,xurl}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdfauthor={Zibo Diao (Tsinghua University)},pdftitle={Equal Tensor Spectra and a Uniform Local Filtering Gap}]{hyperref}
\usepackage{bookmark}
\usepackage{enumitem}
\setlist{itemsep=3pt,topsep=4pt}
\allowdisplaybreaks
\newsavebox{\formulabox}
\newcommand{\fitmath}[1]{%
  \sbox{\formulabox}{$\displaystyle #1$}%
  \ifdim\wd\formulabox>.885\linewidth
    \resizebox{.885\linewidth}{!}{\usebox{\formulabox}}%
  \else\usebox{\formulabox}\fi}
\newcommand{\maketitlepage}[2]{%
  \thispagestyle{empty}
  \pdfbookmark[1]{Title and abstract}{cover}
  \begin{center}
  \vspace*{0.36in}
  {\LARGE\bfseries #1\par}
  \vspace{1.1em}
  {\large Zibo Diao\\[4pt]{\normalsize Tsinghua University}\par}
  \vspace{1.25em}
  {\large\bfseries Abstract\par}
  \end{center}
  \noindent #2\par
  \clearpage}
\begin{document}
\pagenumbering{roman}
\maketitlepage{Equal Tensor Spectra and a Uniform Local Filtering Gap}{For even \(N\ge 2\), let \(X\) be the five-cycle phase tensor over \(\mathbb Z/N\mathbb Z\) and \(Y\) the uniform superposition of its phase-free Pauli stabilizer labels. Diao (Hexagon 2612.01744v1) showed that \(X^{\otimes 2m}\) and \(Y^{\otimes m}\) agree at every ordinary tensor spectral point but cannot be converted into one another with arbitrarily high fidelity for any fixed positive \(m\). When \(m\) is a multiple of four, a single borrowed copy of \(X\), returned unchanged, makes them locally unitarily equivalent.

We prove a uniform bound. Without a catalyst, the normalized squared fidelity in either direction is at most \(99/100\) for all even \(N\ge 2\) and all \(m\ge 1\), even for filters with arbitrarily small nonzero success probability. For positive integers \(a,b\), exact conversion from \(X^{\otimes a}\) to \(Y^{\otimes b}\) is possible precisely when \(a\ge 2b+1\), and from \(Y^{\otimes a}\) to \(X^{\otimes b}\) precisely when \(2a\ge b+1\). The same criteria characterize squared fidelity strictly above \(99/100\). The proof combines a Hellinger estimate for product reweightings of pairwise independent distributions with a rigidity theorem for stabilizer labels.}
\clearpage
\pagenumbering{arabic}
\setlength{\emergencystretch}{6em}
\tolerance=1500

\section{Introduction}

A multiplicative tensor invariant permits cancellation of a nonzero numerical factor. A tensor transformation need not permit cancellation of the corresponding physical resource. How large can the difference be when every ordinary tensor spectral point assigns the same value to the two tensors under comparison?

The five-cycle example of Diao \cite[Appendix B]{DiaoSpectrum} separates numerical cancellation from cancellation of a physical resource. At each fixed even modulus and each fixed number of matched copies, local filters cannot approach the target arbitrarily closely in either direction. This leaves two questions. Can the fidelity approach one as the modulus or the number of copies grows? How many additional input copies suffice for exact conversion?

We give a single upper bound of \(99/100\) on the squared fidelity at matching local dimensions and determine the exact copy thresholds in both directions. Local maps may act jointly on all copies at each party and may have arbitrarily small nonzero success probability. Two ingredients give the uniform bound. The first controls how far a local filter can move a state from its local unitary orbit. The second recovers exact stabilizer labels from sufficiently high overlap.

\subsection{The tensors and the conversion model}

All tensors are over \(\mathbb C\). We use unit vectors to represent pure states. Write \(U\ge V\) if there are local complex linear maps \(A_i\) such that

\[\fitmath{\left(\bigotimes_i A_i\right)U=V.}\]

The maps may be rectangular or singular. Tensor products are grouped by the original parties: each party may act jointly on all its registers, but different parties may not apply a joint map. Unless a catalyst is explicitly displayed, there is no additional shared resource.

We abbreviate \(U^{\otimes a}\) to \(U^a\) and write \(U\simeq_{\mathrm{LU}}V\) for local unitary equivalence, allowing a global phase. For a product map \(A=\bigotimes_i A_i\) with \(AU\ne 0\), define

\[\fitmath{F_A(U,V)=\frac{|\langle V,AU\rangle|^2}{\|AU\|_2^2}.}\]

Rescaling each local map to a contraction does not change this quantity. Thus the model imposes no positive lower bound on the probability of obtaining the indicated output.

For finite abelian groups \(B_i\) and a subgroup \(C\le\prod_i B_i\), the associated subgroup code state is

\[\fitmath{T_C=\frac{1}{\sqrt{|C|}}\sum_{c\in C}\bigotimes_i|c_i\rangle.}\]

Index the five parties by \(\mathbb Z/5\mathbb Z\). For \(N\ge 2\), put \(R=\mathbb Z/N\mathbb Z\), let \(\omega_N=e^{2\pi i/N}\), and write \(G\) for the adjacency matrix of the five-cycle. Thus

\[\fitmath{(Gx)_i=x_{i-1}+x_{i+1},
\qquad
Q(x)=\sum_{i=0}^4x_ix_{i+1}.}\]

Our two tensors are

\[\fitmath{\begin{aligned}
X=\Gamma_N
&=N^{-5/2}\sum_{x\in R^5}\omega_N^{Q(x)}|x\rangle,\\
L_N
&=\{(a,Ga):a\in R^5\},\\
Y=T_{L_N}
&=N^{-5/2}\sum_{a\in R^5}
\bigotimes_{i=0}^4|a_i,a_{i-1}+a_{i+1}\rangle.
\end{aligned}}\]

The local dimensions of \(X\) and \(Y\) are \(N\) and \(N^2\), respectively. The group \(L_N\), with its coordinates grouped by party, is precisely the phase-free stabilizer label group of \(X\).

For a fixed number of parties, an ordinary tensor spectral point is a function \(\Phi\) on all finite-format complex tensors with values in \(\mathbb R_{\ge 0}\). It is monotone under restriction, multiplicative under tensor product, additive under direct sum using separate coordinate blocks at every party, and normalized by \(\Phi(0)=0\) and \(\Phi(1)=1\), where \(1\) is the tensor unit.

\subsection{Main results}

The first two displays in Theorem 1 specialize the spectral identity \cite[Theorem 4.1]{DiaoSpectrum} and the catalytic identity \cite[Corollary 3.5]{DiaoSpectrum}. The fidelity bounds below apply uniformly to the five-cycle states and to the specified classes of subgroup codes.

\textbf{Theorem 1.} Let \(N\ge 2\) be even. Every ordinary five-party tensor spectral point satisfies

\[\fitmath{\Phi(Y)=\Phi(X)^2.}\]

For every integer \(t\ge 1\),

\[\fitmath{\begin{aligned}
\Phi(X^{8t})&=\Phi(Y^{4t}),\\
X^{8t}\otimes X&\simeq_{\mathrm{LU}}Y^{4t}\otimes X.
\end{aligned}}\]

Nevertheless, for every product of local complex linear maps with nonzero output,

\[\fitmath{F_A(X^{8t},Y^{4t})\le\frac{99}{100},
\qquad
F_A(Y^{4t},X^{8t})\le\frac{99}{100}.}\]

More generally, let \(m\ge 1\), let \(D=N^m\), and let \(T_C\) be any five-party finite abelian subgroup code state with every local dimension equal to \(D\). If all one-party reduced density matrices of \(T_C\) have full rank, then

\[\fitmath{F_A(X^m,T_C)\le\frac{99}{100}.}\]

In the reverse direction,

\[\fitmath{F_A(T_C,X^m)\le\frac{99}{100}}\]

without the full-rank hypothesis. Both bounds hold for every product of local linear maps with nonzero output.

The spectral equality follows by cancelling a positive real number. Appendix B of \cite{DiaoSpectrum} rules out exact and arbitrarily close conversion between \(X^{2m}\) and \(Y^m\) in either direction for each fixed even \(N\) and positive \(m\). Taking the subgroup code \(Y^m\) in the general bounds of Theorem 1 gives the same upper bound \(99/100\) for every such pair.

The construction in \cite[Theorem E.5]{DiaoSpectrum} bounds the overhead. Theorem 2 determines the minimum input size for every output size, including the cases adjacent to the equal-dimension boundary of \cite[Appendix B]{DiaoSpectrum}.

\textbf{Theorem 2.} For every even \(N\ge 2\) and all positive integers \(a,b\),

\[\fitmath{\begin{aligned}
X^a\ge Y^b&\quad\Longleftrightarrow\quad a\ge 2b+1,\\
Y^a\ge X^b&\quad\Longleftrightarrow\quad 2a\ge b+1.
\end{aligned}}\]

Both equivalences remain valid if exact restriction is replaced by the existence of a product of local linear maps with nonzero output and normalized squared fidelity strictly greater than \(99/100\) with the target.

In particular, with rates measured in output copies per input copy, both exact conversion and conversion with squared fidelity tending to one have rates

\[\fitmath{R(X\to Y)=\frac12,
\qquad
R(Y\to X)=2.}\]

For the resource blocks \(\mathcal A=X^8\) and \(\mathcal B=Y^4\), both rates are one. For every \(t\ge 1\), converting \(t\) blocks to \(t\) blocks has a uniform gap in both directions, whereas converting \(t+1\) blocks to \(t\) blocks is exact.

The exact rates are those of \cite[Corollary E.6]{DiaoSpectrum}. The finite-copy criteria above also give these rates for approximation with squared fidelity tending to one.

\subsection{Euclidean spectral prices}

There is also an explicit geometric description of the spectral equality. For a nonempty finite set \(S\) of points in Euclidean space, define its normalized Gaussian mean width by

\[\fitmath{W(S)=\sqrt{2\pi}\,\mathbb E_g\max_{x\in S}\langle g,x\rangle,}\]

where \(g\) is a standard Gaussian vector in a finite-dimensional real space containing the points.

For every ordinary compatible spectral pricing system \(H\) on an entire Euclidean flat, and any placement \(x_0,\ldots,x_4\) of the five parties, we obtain

\[\fitmath{\begin{aligned}
S^{(2)}&=\{x_i+x_j:0\le i<j\le 4\},\\
H(X;x)&=W(S^{(2)})\log_2 N,\\
H(Y;x)&=2W(S^{(2)})\log_2 N.
\end{aligned}}\]

In particular, the prices of \(X^{8t}\) and \(Y^{4t}\) agree separately in every such system, not merely after optimization over systems.

The existence and normalization results in \cite{ref1} and the subgroup-code formula in \cite{ref2} are the inputs to the stabilizer cut formula proved in \cite[Theorem 4.2]{DiaoSpectrum}. That theorem already covers arbitrary placements, including repeated sites. Section 4 recalls its proof and evaluates the cut integral for the five-cycle. The sum of the two largest projections is the support function of the pair sums \(S^{(2)}\), which gives the displayed expression for the prices.

\subsection{Proof ideas and relation to earlier work}

The catalytic construction is due to Diao \cite[Theorems 3.1 and 3.4 and Corollary 3.5]{DiaoSpectrum}. It also yields the pointwise spectral and cut-rank equalities \cite[Theorem 4.1]{DiaoSpectrum}. Section 3 recalls these arguments to fix the label conventions used in the filtering problem.

A finite abelian stabilizer state \(T\) has, after a local translation, constant-modulus amplitudes on a subgroup \(C\), with phases given by a quadratic function \(q\). Its polarization is a bicharacter. An integral change of variables on two copies of \(T\) and one copy of \(\overline T\) separates one copy of \(T\) from a bilinear phase. A Fourier transform converts that bilinear phase to the uniform superposition \(T_M\) of the stabilizer labels. A second integral change of variables reverses the phases of four copies. Together these give

\[\fitmath{T^{8t+1}\simeq_{\mathrm{LU}}T\otimes T_M^{4t}.}\]

The normal form agrees with that of Bermejo-Vega and Van den Nest \cite{ref3}. CSS doubling for subsystem stabilizer codes \cite{ref4} is a related construction. For the five-cycle, the argument in \cite[Appendix B]{DiaoSpectrum} gives a positive loss for each fixed pair \(N,m\). We seek a single positive lower bound for the loss over all such pairs.

A related argument for four-party perfect stabilizer states of local dimension \(2^k\) gives a filtering gap via local Clifford equivalence \cite[Theorem 6 and Corollary 2]{DiaoFour}. The five-cycle problem involves five parties and arbitrary even moduli. We use the following two quantitative estimates.

First, we prove that local filtering of a state with maximally mixed two-party marginals is quantitatively rigid. After polar decomposition of the filters, one obtains a probability distribution \(p\) with pairwise independent coordinates and a distribution \(q\) formed by multiplying \(p\) by one nonnegative weight per coordinate and renormalizing. We show that the joint Hellinger distance is controlled by the Hellinger deviations of the marginals, or by the distance from \(q\) to any distribution having the original one-coordinate marginals.

The resulting quantum estimate controls distance to the local unitary orbit of the fixed source state. Its optimal dependence on the number \(k\) of parties is linear globally and of order \(\sqrt{k}\) in a small-error regime when the comparison quantity is the Euclidean aggregate of the marginal Hellinger deviations. We prove matching lower bounds even after optimization over all local unitaries.

Local filtering normal forms \cite{ref8} and tensor scaling \cite{ref9,ref10} provide context for the balancing problem. Stability questions for regularized optimal transport and Schr{\"{o}}dinger bridges are studied in \cite{ref11,ref12,ref13}. Our probability estimate fixes a pairwise independent reference distribution, allows structural zeros, and does not require a bound on the logarithms of the weights. Exact balancing alone would not provide the uniform approximate conclusion needed here.

Second, we prove a discrete rigidity theorem for stabilizer states. Suppose that a source stabilizer is generated by its subgroups on minimal supports of size at least three. If its squared overlap with another stabilizer state, after local unitaries, exceeds \(7/8\), then there is an exact partywise isomorphism of the label groups preserving all local commutation factors. This conclusion applies even when the local alphabet groups on the two sides are not assumed isomorphic.

The local unitary versus local Clifford problem for stabilizer states is studied in \cite{ref5}. Local projection tests for binary stabilizer labels \cite{ref6} and the use of minimal supports to find CSS representatives \cite{ref7} are particularly relevant to our algebraic argument. Our input is a quantitative overlap condition, and the argument handles arbitrary finite abelian local alphabets. Character averaging is essential: distinct commutation factors can be arbitrarily close as complex numbers, but a nontrivial character has average zero.

For the five-cycle, the argument in \cite[Appendix B]{DiaoSpectrum} forces a matrix over \(\mathbb Z/N\mathbb Z\) to satisfy the following equation if a subgroup code representative exists.

\[\fitmath{A+A^{\mathsf T}=I.}\]

The diagonal equations are impossible for even \(N\). Together the two rigidity estimates turn this contradiction into a uniform fidelity bound. To see what remains beyond the asymptotic rates \cite[Corollary E.6]{DiaoSpectrum}, consider \(b\) output copies of \(Y\). The construction in \cite[Theorem E.5]{DiaoSpectrum} uses \(2b+3\) copies of \(X\). Section 7 uses a three-coloring of the cycle to attain \(2b+1\) and proves optimality in both directions, even if one only asks for squared fidelity strictly above \(99/100\).

\subsection{Scope and limitations}

The full-rank assumption for arbitrary subgroup code targets is necessary for the forward filtering gap: a product state is itself a subgroup code state and can be obtained by rank-one local maps. The generalization to arbitrary full-rank subgroup codes concerns the gap, not spectral equality.

The parity assumption is also necessary. For odd \(N\ge 3\), one has \(X\otimes\overline X\simeq_{\mathrm{LU}}Y\), and consequently \(X^{8t}\simeq_{\mathrm{LU}}Y^{4t}\) without a catalyst.

Finally, the dimension-independent linear filtering estimate uses the Hilbert--Schmidt distance between square roots of density matrices. Replacing it by the trace norm of the density-matrix difference makes the linear estimate false. We give counterexamples for the norm choice and for weakening the two-party uniformity hypothesis.

\section{Tensor operations and finite abelian stabilizers}

\subsection{Distances, marginals, and cut ranks}

All local Hilbert spaces have positive finite dimension. For a unit vector \(\psi\) and a set \(I\) of parties, write

\[\fitmath{\rho_I^\psi=\operatorname{tr}_{I^c}|\psi\rangle\langle\psi|.}\]

We abbreviate singleton subscripts to \(i\). A pure state is 1-uniform if every one-party marginal is maximally mixed, and 2-uniform if every two-party marginal is maximally mixed. For \(k\ge 2\), 2-uniformity implies 1-uniformity.

For unit vectors \(\xi,\eta\), define

\[\fitmath{F(\xi,\eta)=|\langle\xi,\eta\rangle|^2,
\qquad
\partial(\xi,\eta)=\min_{|\lambda|=1}\|\xi-\lambda\eta\|_2.}\]

Then

\[\fitmath{\begin{aligned}
\partial(\xi,\eta)^2&=2-2\sqrt{F(\xi,\eta)},\\
1-F(\xi,\eta)
&=\partial(\xi,\eta)^2-\frac14\partial(\xi,\eta)^4.
\end{aligned}}\tag{1}\]

The distance to a local unitary orbit is

\[\fitmath{d_{\mathrm{LU}}(\xi,\psi)
=\min_{U_i\ \mathrm{unitary}}
\left\|\xi-\left(\bigotimes_iU_i\right)\psi\right\|_2.}\]

The minimum is attained by compactness. Global phases can be included in one local unitary, so

\[\fitmath{d_{\mathrm{LU}}(\xi,\psi)^2
=2-2\sqrt{\max_{U_i}F\left(\xi,\left(\bigotimes_iU_i\right)\psi\right)}.}\]

The phase-adjusted distance satisfies the triangle inequality. In particular,

\[\fitmath{d_{\mathrm{LU}}(\eta,\psi)
\le\partial(\eta,\xi)+d_{\mathrm{LU}}(\xi,\psi).}\]

We use the Frobenius norm \(\|A\|_F=(\operatorname{tr}A^*A)^{1/2}\) and trace norm \(\|A\|_1=\operatorname{tr}\sqrt{A^*A}\).

Write \(r_T(I)\) for the matrix rank of the flattening of \(T\) across \(I\mid I^c\). A nonzero tensor has rank one across a trivial cut. Local linear maps do not increase any cut rank, since on a flattening they act by left and right multiplication.

We will repeatedly use the following overlap bound. Suppose \(\xi,\eta\) have Schmidt ranks \(r,s\) across a cut, and the nonzero Schmidt coefficients of \(\eta\) are equal. If \(P,Q\) are their respective reduced support projections on the same side, then

\[\fitmath{F(\xi,\eta)
\le\|(P\otimes I)\eta\|_2^2
=\frac{\operatorname{tr}(PQ)}s
\le\min\{1,r/s\}.}\]

The first inequality follows from \((P\otimes I)\xi=\xi\). If both nonzero Schmidt spectra are flat, interchanging the vectors also gives \(F(\xi,\eta)\le s/r\). These inequalities do not require the support projections to coincide.

\subsection{Pauli labels}

Let \(B\) be a finite abelian group written additively, and let \(\widehat B\) be its group of unit-circle-valued characters. On \(\mathbb C[B]\), define

\[\fitmath{\begin{aligned}
\mathsf X(a)|x\rangle&=|x+a\rangle,\\
\mathsf Z(\chi)|x\rangle&=\chi(x)|x\rangle,\\
W(a,\chi)&=\mathsf X(a)\mathsf Z(\chi).
\end{aligned}}\]

The phase-free label group is \(P(B)=B\oplus\widehat B\). Its alternating commutation bicharacter is

\[\fitmath{\Omega((a,\chi),(b,\eta))
=\chi(b)\overline{\eta(a)}.}\]

Thus \(W(u)W(v)=\Omega(u,v)W(v)W(u)\).

We recall the finite-group facts needed below. A character on a subgroup \(H\le B\) extends to \(B\). Indeed, for \(a\notin H\), let \(r\) be the least positive integer with \(ra\in H\). Choose a unit complex number \(z\) with \(z^r=\chi(ra)\), and put

\[\fitmath{\widetilde\chi(h+ja)=\chi(h)z^j.}\]

This is well defined on \(H+\langle a\rangle\). Iteration gives the extension. There are exactly \(r\) choices at this step, which also proves \(|\widehat B|=|B|\). Extending characters from cyclic subgroups shows that characters separate points.

Consequently, \(\Omega\) is nondegenerate: a label commuting with every label is zero. For \(d=|B|\), the operators \(W(u)\) form an orthonormal basis of the matrix space under

\[\fitmath{\langle A,B\rangle_d=\frac1d\operatorname{tr}(A^*B).}\]

A nonzero translation has trace zero, and a nontrivial character sums to zero on the group, giving the required orthogonality.

For several parties, take \(B=\prod_i B_i\) and identify \(P(B)\) with \(\bigoplus_iP(B_i)\). The global commutation factor is the product of the local ones.

\subsection{Stabilizer states and their reductions}

A pure finite abelian Pauli stabilizer state \(\psi\) has a label subgroup \(M\le P(B)\) and phases \(\alpha(w)\) such that

\[\fitmath{S(w)=\alpha(w)W(w),\qquad w\in M,}\]

is a group homomorphism into the unitary group, all its operators fix \(\psi\), and their common fixed space is one-dimensional.

For \(I\) a set of parties, put

\[\fitmath{d_I=\prod_{i\in I}|B_i|,
\qquad
M[I]=\{w\in M:\operatorname{supp}w\subseteq I\}.}\]

Here \(\operatorname{supp}w=\{i:\pi_iw\ne0\}\), with \(\pi_i\) the coordinate projection. For \(w\in M[I]\), write \(S(w)=S_I(w)\otimes I_{I^c}\), including the entire scalar phase in \(S_I(w)\).

For a label subgroup, its orthogonal complement is taken with respect to \(\Omega\).

\textbf{Lemma 3.} A pure stabilizer state as above satisfies

\[\fitmath{|M|=|B|,
\qquad
M=M^\perp.}\]

Its reduced density matrices satisfy

\[\fitmath{\rho_I^\psi=\frac1{d_I}\sum_{w\in M[I]}S_I(w),
\qquad
\operatorname{rank}\rho_I^\psi=\frac{d_I}{|M[I]|}.}\tag{2}\]

Every nonzero eigenvalue of a fixed reduction is equal.

\textbf{Proof.} The group average

\[\fitmath{\frac1{|M|}\sum_{w\in M}S(w)}\]

is the orthogonal projection onto the common fixed space. Only the identity label contributes to its trace, which is therefore \(|B|/|M|\). The projection has rank one, proving \(|M|=|B|\).

Commutativity gives \(M\subseteq M^\perp\). Nondegeneracy and character extension imply

\[\fitmath{|M^\perp|=\frac{|P(B)|}{|M|}=|B|.}\]

Indeed, the homomorphism from \(P(B)\) to \(\widehat M\) given by the commutation pairing is surjective, with kernel \(M^\perp\). Hence \(M=M^\perp\).

If \(W(u)\) has \(\psi\) as an eigenvector, applying its commutation relation with each \(S(w)\) to \(\psi\) shows that \(u\in M^\perp=M\). Thus \(M\) is the full phase-free stabilizer label group.

Taking a partial trace of the rank-one group average eliminates exactly the terms whose labels have support outside \(I\). This gives the first formula in (2). The resulting operator is \(|M[I]|/d_I\) times a subgroup-average projection. Its trace is one, proving the rank formula and flatness.

In particular,

\[\fitmath{\rho_I^\psi=I/d_I
\quad\Longleftrightarrow\quad
M[I]=\{0\}.}\]

For a subgroup code \(C\le B\), let \(C^\perp\le\widehat B\) now denote the annihilator of \(C\). Its state \(T_C\) has stabilizer label group

\[\fitmath{M_C=C\oplus C^\perp.}\]

Translations by \(C\) permute the summands of \(T_C\), and characters in \(C^\perp\) act trivially on them. These operators form a group because the character factors evaluate to one on all translations in \(C\). Its order is \(|C||C^\perp|=|B|\), so the group-average trace calculation gives a one-dimensional fixed space.

A consequence important for Theorem 1 is that any full-rank one-party reduction of a subgroup code state is maximally mixed.

\subsection{The five-cycle stabilizer}

The polarization identity

\[\fitmath{Q(x+a)-Q(x)-Q(a)=x^{\mathsf T}Ga}\]

holds over \(R\), including when \(N\) is even. It uses no division by two.

Identify \(R^5\) with its character group through the standard dot product. The operators

\[\fitmath{S(a)=\omega_N^{Q(a)}\mathsf X(a)\mathsf Z(Ga)}\]

fix \(X\), and the polarization identity gives \(S(a)S(b)=S(a+b)\). There are \(N^5\) labels, so Lemma 3 identifies the full label group with \(L_N\).

For \(X^m\), put \(A=R^m\) and \(D=N^m\). Identifying \(A\) with its dual through the dot product, the local commutation factor and global stabilizer group are

\[\fitmath{\begin{aligned}
\Omega((x,z),(x',z'))
&=\omega_N^{z^{\mathsf T}x'-{z'}^{\mathsf T}x},\\
M&=\left\{
\bigl(x_i,x_{i-1}+x_{i+1}\bigr)_{i=0}^4:
x_i\in A
\right\}.
\end{aligned}}\tag{3}\]

\textbf{Lemma 4.} For every \(N\ge 2\) and \(m\ge 1\), the state \(X^m\) is 2-uniform. For the consecutive triple \(J_i=\{i-1,i,i+1\}\), the subgroup \(M[J_i]\) consists exactly of the labels corresponding to

\[\fitmath{\mathsf Z_{i-1}(u)\mathsf X_i(u)\mathsf Z_{i+1}(u),
\qquad u\in A.}\]

These five subgroups generate \(M\).

\textbf{Proof.} Suppose a label is supported on at most two vertices. Its translation coordinates vanish outside these vertices. For adjacent vertices \(i,i+1\), the phase coordinates at \(i-1,i+2\) force \(x_i=x_{i+1}=0\). For nonadjacent vertices \(i,i+2\), the phase coordinates at \(i-1,i+3\) force \(x_i=x_{i+2}=0\). Thus every label supported on at most two parties is zero. Lemma 3 gives 2-uniformity.

For a label supported on \(J_i\), the translation coordinates at \(i-2,i+2\) vanish. The phase coordinates there then force \(x_{i-1}=x_{i+1}=0\). Only \(x_i=u\) remains free. Independent choices of the five translation coordinates generate the entire group in (3).

For any set \(I\) of the five parties, define \(s(I)=\min\{|I|,5-|I|\}\). By 2-uniformity and equality of complementary Schmidt ranks,

\[\fitmath{r_X(I)=N^{s(I)}.}\]

\section{A catalytic identity for stabilizer states}

We recall the identities underlying the first part of Theorem 1. For a pure finite abelian stabilizer state \(T\) with label group \(M\), let \(T_M\) be the subgroup code state whose local alphabets are \(P(B_i)\) and whose code is \(M\). Complex conjugation is taken in the specified computational bases.

Theorem 5 collects the conjugate-pair identity \cite[Theorem 3.1]{DiaoSpectrum}, the four-copy identity \cite[Theorem 3.4]{DiaoSpectrum}, the \(8t+1\) identity \cite[Corollary 3.5]{DiaoSpectrum}, and the pointwise spectral and cut-rank identities \cite[Theorem 4.1]{DiaoSpectrum}. We include the derivation for use in Sections 4 and 7.

\textbf{Theorem 5.} For every pure finite abelian Pauli stabilizer state \(T\),

\[\fitmath{T^2\otimes\overline T\simeq_{\mathrm{LU}}T\otimes T_M,
\qquad
T^4\simeq_{\mathrm{LU}}\overline T^{\,4}.}\]

Consequently, for every \(t\ge 1\),

\[\fitmath{T^{8t+1}\simeq_{\mathrm{LU}}T\otimes T_M^{4t}.}\]

For every ordinary tensor spectral point on the given parties, and every cut \(I\),

\[\fitmath{\Phi(T_M)=\Phi(T)^2,
\qquad
r_{T_M}(I)=r_T(I)^2.}\]

\subsection{Quadratic phase normal form}

\textbf{Proof.} Let \(B=\prod_i B_i\), and define

\[\fitmath{C=\pi_BM,
\qquad
K=\{\chi:(0,\chi)\in M\}.}\]

Commutativity gives \(K\subseteq C^\perp\). Both groups have order \(|B|/|C|\), so \(K=C^\perp\).

Choose a word \(s\) with nonzero amplitude in \(T\). The pure phase stabilizers imply that any other support word \(x\) satisfies \(\chi(x-s)=1\) for every \(\chi\in C^\perp\). Characters of \(B/C\) separate points, so \(x-s\in C\). Conversely, every \(a\in C\) occurs as the translation part of a stabilizer. The whole coset \(s+C\) therefore belongs to the support, and all its amplitudes have equal modulus.

Translation by \(-s\) changes only the scalar phases of Weyl operators, not their labels. After this local translation and a global phase adjustment, we may write

\[\fitmath{T=|C|^{-1/2}\sum_{x\in C}q(x)|x\rangle,
\qquad
|q(x)|=1,\quad q(0)=1.}\]

For the conjugate state, apply the conjugate local change of basis.

If \((a,\chi)\in M\), the stabilizer equation gives

\[\fitmath{q(x+a)=q(a)q(x)\chi(x),\qquad x\in C.}\]

Consequently,

\[\fitmath{b(a,x)=\frac{q(a+x)}{q(a)q(x)}}\]

is a symmetric bicharacter. For fixed \(a\), it is the restriction to \(C\) of any character paired with \(a\) in \(M\). Symmetry gives the character property in the other variable. The fiber of \(M\) over \(a\) is a coset of \(C^\perp\), so

\[\fitmath{M=\{(a,\chi):a\in C,\ \chi|_C=b(a,\cdot)\}.}\]

This proves the normal form needed from the setting of \cite{ref3}.

\subsection{Separating a conjugate pair}

On three registers, express the old variables as

\[\fitmath{r=z+x,\qquad s=z+y,\qquad t=z+x+y.}\]

The inverse is

\[\fitmath{z=r+s-t,\qquad x=t-s,\qquad y=t-r.}\]

These are integral transformations, valid over every finite abelian group. They act separately at each party and permute \(C^3\).

The bicharacter identity gives

\[\fitmath{q(z+x)q(z+y)\overline{q(z+x+y)}
=q(z)\overline{b(x,y)}.}\]

Thus the transformed state \(T^2\otimes\overline T\) is

\[\fitmath{|C|^{-3/2}\sum_{z,x,y\in C}
q(z)\overline{b(x,y)}|z,x,y\rangle.}\]

Apply the local Fourier transforms on the third register, with convention

\[\fitmath{|y\rangle\longmapsto
|B|^{-1/2}\sum_{\chi\in\widehat B}\chi(y)|\chi\rangle.}\]

Character orthogonality implies that

\[\fitmath{\sum_{y\in C}\overline{b(x,y)}\chi(y)}\]

equals \(|C|\) if \(\chi|_C=b(x,\cdot)\), and zero otherwise. The resulting vector is

\[\fitmath{\frac1{\sqrt{|C||B|}}
\sum_{\substack{z\in C\\(x,\chi)\in M}}
q(z)|z,x,\chi\rangle
=T\otimes T_M.}\]

Here \(|M|=|B|\) gives the normalization. This proves the first local unitary identity.

\subsection{Reversing four copies}

Let \(E\) be the exponent of \(B\). The case \(E=1\) is immediate. Otherwise, we first find integers \(a,b,c,d\) such that

\[\fitmath{a^2+b^2+c^2+d^2\equiv-1\pmod E.}\]

For an odd prime \(p\), the set of squares modulo \(p\) and the set of negative one minus a square both have \((p+1)/2\) elements. They intersect, giving a representation of \(-1\) by two squares, with at least one component nonzero modulo \(p\). If \(u\) is such a component, changing \(u\) to \(u+hp^\ell\) changes its square modulo \(p^{\ell+1}\) by \(2uhp^\ell\). Since \(2u\) is invertible modulo \(p\), the representation lifts successively to all powers of \(p\).

For powers of two, start with

\[\fitmath{2^2+1^2+1^2+1^2=7\equiv-1\pmod 8.}\]

Given a solution modulo \(2^\ell\), with \(\ell\ge 3\), change an odd component \(u\) to \(u+2^{\ell-1}h\). Its square changes modulo \(2^{\ell+1}\) by \(2^\ell uh\), so one of \(h=0,1\) gives the next lift. The Chinese remainder theorem combines the prime-power solutions componentwise.

Consider the integer matrix

\[\fitmath{M_0=
\begin{pmatrix}
a&-b&-c&-d\\
b&a&-d&c\\
c&d&a&-b\\
d&-c&b&a
\end{pmatrix}.}\]

Multiplication gives

\[\fitmath{M_0^{\mathsf T}M_0
=(a^2+b^2+c^2+d^2)I_4
\equiv-I_4\pmod E.}\]

Thus \(-M_0^{\mathsf T}\) is its inverse on \(B^4\). Both matrices preserve \(C^4\), since their entries are integers.

Write

\[\fitmath{q_4(x)=\prod_{j=1}^4q(x_j),
\qquad
b_4(x,y)=\prod_{j=1}^4b(x_j,y_j).}\]

Every value of \(b\) has order dividing \(E\), because \(b(x,y)^E=b(Ex,y)=1\). Bicharacter multiplicativity and the matrix identity therefore imply

\[\fitmath{b_4(M_0x,M_0y)=\overline{b_4(x,y)}.}\]

The polarization of \(q_4(M_0x)q_4(x)\) is identically one. This function is consequently a character on \(C^4\). Extend it to \(B^4\), factor the extension into local characters, and remove it by local diagonal unitaries after the change of variables from \(M_0x\) to \(x\). The remaining phase is \(\overline{q_4(x)}\).

This proves \(T^4\simeq_{\mathrm{LU}}\overline T^{\,4}\). The argument requires no assumption that \(q(x)^E=1\).

\subsection{Reusing the catalyst}

Transform four of eight copies of \(T\) into conjugate copies. With one additional copy of \(T\), apply the first identity four times, each time pairing a copy of \(T\) with a copy of \(\overline T\) and returning the additional \(T\). This gives

\[\fitmath{T^9\simeq_{\mathrm{LU}}T\otimes T_M^4.}\]

Reusing the same returned copy proves the identity for \(8t+1\) copies.

Every nonzero tensor restricts to the tensor unit by selecting a nonzero coordinate and absorbing its scalar value. Hence \(\Phi(T)\ge 1\). Local invertible transformations preserve spectral values, so

\[\fitmath{\Phi(T)^9=\Phi(T)\Phi(T_M)^4.}\]

Cancellation in the positive real numbers and taking the positive fourth root yield \(\Phi(T_M)=\Phi(T)^2\).

Cut ranks are also multiplicative under tensor product and invariant under local invertible transformations. The same identity gives \(r_{T_M}(I)=r_T(I)^2\) for every nontrivial cut. Both sides equal one on trivial cuts. This completes the proof.

For \(T=X\), the identities in \cite[Corollary 3.5 and Theorem 4.1]{DiaoSpectrum} give the spectral and catalytic assertions of Theorem 1. The cut ranks are

\[\fitmath{r_X(I)=N^{s(I)},
\qquad
r_Y(I)=N^{2s(I)}.}\]

In particular, \(Y\) is 2-uniform in local dimension \(N^2\), by Lemma 3.

\section{Euclidean spectral prices}

\subsection{The two external inputs}

Identify an entire Euclidean flat with \(\mathbb R^d\). An ordinary compatible spectral pricing system assigns a price \(H(T;x)\) to every finite tensor and placement of its indices. Indices at the same location are combined, and unused locations carry one-dimensional factors.

On every finite location set \(S\) of positive diameter, there is an ordinary spectral point \(\Phi_S\) and a scale \(\delta(S)>0\) such that

\[\fitmath{H(T;x)=\delta(S)\log_2\Phi_S(T).}\]

Extending the location set leaves the price unchanged. A nonzero tensor at a single location has price zero, and \(H(0)=-\infty\). The price of a binary wire is the Euclidean distance between its endpoints.

For the shared-label tensor

\[\fitmath{\Delta_S(q)=\sum_{j=1}^q\bigotimes_{s\in S}e_j,}\]

direct-sum additivity gives \(\delta(S)=H(\Delta_S(2))\) when \(S\) has positive diameter.

We use the following two results, with these hypotheses.

The existence and normalization theorems in \cite[Theorems 1.1 and 5.3]{ref1} give ordinary compatible systems on an entire Euclidean flat and identify the shared-label price in every such system:

\[\fitmath{\delta(S)=W(S),
\qquad
H(\Delta_S(q))=W(S)\log_2q.}\]

The width is translation invariant, since a common translation adds a mean-zero Gaussian variable to the maximum. For points in a larger real Hilbert space, the Gaussian calculation can be made in a finite-dimensional subspace containing the points.

The Gaussian cut formula in \cite{ref2} states that for a finite abelian subgroup code \(C\), every such system satisfies

\[\fitmath{H(T_C;x)=\frac{\sqrt{2\pi}}2
\mathbb E_g\int_{\mathbb R}
\log_2r_{T_C}(S_{g,u})\,du,}\]

where

\[\fitmath{S_{g,u}=\{j:\langle g,x_j\rangle>u\},
\qquad
r_{T_C}(I)=\frac{|\pi_I C||\pi_{I^c}C|}{|C|}.}\]

These are the only external results used in the proofs. In particular, the second result is applied to a subgroup of a product of finite abelian groups, over \(\mathbb C\), with compatibility on the entire flat and with coincident indices combined. Multiplying a nonzero tensor by a scalar does not change its ordinary spectral value, so normalization of the code state is immaterial to the application.

\subsection{Transferring the cut formula}

The first assertion of Theorem 6 restates the stabilizer cut formula of \cite[Theorem 4.2]{DiaoSpectrum} under the subgroup-code hypothesis \cite{ref2}. We then specialize the formula to the two five-cycle tensors.

\textbf{Theorem 6.} For any finite abelian Pauli stabilizer pure state \(T\), every ordinary compatible spectral pricing system on an entire Euclidean flat satisfies

\[\fitmath{H(T;x)=\frac{\sqrt{2\pi}}2
\mathbb E_g\int_{\mathbb R}
\log_2r_T(S_{g,u})\,du.}\]

For the five-cycle states, for every \(N\ge 2\) and every placement of the five indices,

\[\fitmath{\begin{aligned}
H(X;x)&=W(S^{(2)})\log_2N,\\
H(Y;x)&=2W(S^{(2)})\log_2N,\\
H(X^{8t};x)&=H(Y^{4t};x)
=8tW(S^{(2)})\log_2N.
\end{aligned}}\]

\textbf{Proof.} Give all copies in Theorem 5 the same placement. If several parties occupy one location, the tensor product of their local unitaries is still a unitary at the combined location. Additivity of prices under nonzero tensor products therefore gives

\[\fitmath{9H(T;x)=H(T;x)+4H(T_M;x).}\]

Hence \(H(T_M;x)=2H(T;x)\). Applying the Gaussian cut formula to the subgroup code \(M\), and using \(r_{T_M}(I)=r_T(I)^2\), proves the first assertion.

For the five-cycle, fix \(g\) and order the five projection values as

\[\fitmath{u_1\ge u_2\ge u_3\ge u_4\ge u_5.}\]

By the cut-rank formula for \(X\),

\[\fitmath{\begin{aligned}
\int_{\mathbb R}s(S_{g,u})\,du
&=(u_1-u_2)+2(u_2-u_3)\\
&\quad+2(u_3-u_4)+(u_4-u_5)\\
&=u_1+u_2-u_4-u_5.
\end{aligned}}\]

Tied projections simply contribute intervals of length zero. The distributions of \(g\) and \(-g\) are identical, so the expectation of the last expression is \(2\mathbb E_g(u_1+u_2)\). Moreover,

\[\fitmath{u_1+u_2=\max_{i<j}\langle g,x_i+x_j\rangle.}\]

Substitution in the cut formula proves the expression for \(H(X;x)\). The remaining formulas follow from the price identity and tensor-product additivity.

If \(S=\{x_0,\ldots,x_4\}\) has positive diameter, the normalized spectral point on the combined indices satisfies

\[\fitmath{\Phi_S(X^{8t})=\Phi_S(Y^{4t})
=N^{8tW(S^{(2)})/W(S)}.}\]

If all locations coincide, the prices are zero and no division by \(W(S)\) is needed.

The formulas hold separately in every compatible system. Their common value is therefore also the value of any supremum, infimum, or probability average over these systems. No interchange of optimization and tensor multiplication for general tensors is involved.

\section{Two rigidity theorems}

We next state the two estimates that turn exact algebraic inequivalence into a uniform filtering gap. We first derive the conversion results from these estimates and then prove the estimates themselves.

\subsection{Rigidity of local filtering}

Let \(k\ge 2\), put \(k_*=\max\{k,5\}\), and let \(\psi\) be a 2-uniform pure state with local dimensions \(d_i\). For square local maps \(A_i\) with nonzero joint output, write

\[\fitmath{\varphi=
\frac{(\bigotimes_i A_i)\psi}
{\|(\bigotimes_i A_i)\psi\|_2}.}\]

Define the quantum marginal Hellinger deviations by

\[\fitmath{h_i^{\mathrm q}
=\left\|\sqrt{\rho_i^\varphi}
-\frac{I_{d_i}}{\sqrt{d_i}}\right\|_F,}\]

and set

\[\fitmath{D_{\mathrm q}^2=\sum_i(h_i^{\mathrm q})^2,
\qquad
h_{\max}^{\mathrm q}=\max_i h_i^{\mathrm q}.}\]

\textbf{Theorem 7.} For any 1-uniform pure state \(\eta\) of the same format, let

\[\fitmath{\epsilon_{\mathrm q}
=\min\left\{\partial(\varphi,\eta),\frac52D_{\mathrm q}\right\}.}\]

Then

\[\fitmath{d_{\mathrm{LU}}(\varphi,\psi)
\le\frac{35\sqrt2}{18}k_*\epsilon_{\mathrm q}.}\]

If \(\epsilon_{\mathrm q}<18/(35k_*)\), then

\[\fitmath{d_{\mathrm{LU}}(\varphi,\psi)
\le\sqrt{\frac{5k_*}{3}}\,\epsilon_{\mathrm q}.}\]

For \(2\le k\le 5\), one has the numerical improvement

\[\fitmath{\epsilon_{\mathrm q}\le\frac1{\sqrt{99}}
\quad\Longrightarrow\quad
d_{\mathrm{LU}}(\varphi,\psi)\le\frac1{\sqrt{15}}.}\]

In particular, without specifying a reference state,

\[\fitmath{d_{\mathrm{LU}}(\varphi,\psi)
\le\frac{175\sqrt2}{36}k_*\sqrt{k}\,h_{\max}^{\mathrm q}.}\]

The constants do not depend on any local dimension or on a minimum singular value of the filters.

\subsection{Rigidity of stabilizer labels}

A nonempty set \(J\) of parties is a minimal support of \(M\) if \(M[J]\ne\{0\}\) and \(M[K]=\{0\}\) for every \(K\subsetneq J\). The generation condition we use is that there exists a family \(\mathcal J\) of minimal supports such that

\[\fitmath{|J|\ge3\quad(J\in\mathcal J),
\qquad
M=\sum_{J\in\mathcal J}M[J].}\tag{4}\]

Lemma 4 shows that the five-cycle satisfies (4) for every positive tensor power, with \(\mathcal J\) consisting of the consecutive triples.

\textbf{Theorem 8.} Let \(\psi,\eta\) be finite abelian Pauli stabilizer pure states with label groups \(M,M'\), respectively. Suppose \(M\) satisfies (4). The local alphabet groups \(B_i,B_i'\) need only satisfy \(|B_i|=|B_i'|=d_i\).

If there are local unitaries \(U_i\) with

\[\fitmath{F\left(\left(\bigotimes_iU_i\right)\psi,\eta\right)>\frac78,}\]

then there are group isomorphisms

\[\fitmath{\Theta_i:P(B_i)\longrightarrow P(B_i')}\]

such that

\[\fitmath{\begin{aligned}
\Omega_i'(\Theta_i u,\Theta_i v)&=\Omega_i(u,v),\\
\left(\bigoplus_i\Theta_i\right)M&=M'.
\end{aligned}}\]

These isomorphisms lift, with phase corrections, to an exact local unitary equivalence of \(\psi\) and \(\eta\). The exact local unitaries need not be the original \(U_i\).

Thus, if \(\psi,\eta\) are not locally unitarily equivalent,

\[\fitmath{\max_{U_i}F\left(\left(\bigotimes_iU_i\right)\psi,\eta\right)
\le\frac78.}\]

We record two consequences of (4) that are useful independently of the approximate statement.

First, \(\pi_iM=P(B_i)\) at every party. For a nontrivial \(B_i\), the party must occur in a generating support: otherwise every label supported only at \(i\) would commute with \(M\), and hence belong to \(M=M^\perp\), contradicting \(\pi_iM=0\). Minimality of a generating support containing \(i\) excludes nonzero singleton labels. If \(\iota_i\) embeds a local label by filling the other coordinates with zeros, then

\[\fitmath{\begin{aligned}
(\pi_iM)^\perp
&=\{u:\iota_i u\in M^\perp\}\\
&=\{u:\iota_i u\in M\}
=\{0\}.
\end{aligned}}\]

Nondegeneracy proves surjectivity. The claim also holds for a trivial \(B_i\).

Second, \(\psi\) is 2-uniform. If a nonzero stabilizer label \(w\) had support \(\{i,j\}\), surjectivity and nondegeneracy would give a generator \(x\in M[J]\) whose local commutation factor with \(w\) at \(i\) is nontrivial. Such a generator exists because the designated subgroups generate \(M\). Global commutativity forces \(j\in J\). But \(w\) would then be supported on a proper subset of the minimal support \(J\), a contradiction. Lemma 3 finishes the argument.

\subsection{Combining the estimates}

\textbf{Corollary 9.} Let \(k\ge 2\), let the source stabilizer state \(\psi\) satisfy (4), and let \(\eta\) be a same-format finite abelian Pauli stabilizer state with full-rank one-party reductions. If the states are not locally unitarily equivalent, every normalized nonzero output \(\varphi\) of square local filters on \(\psi\) satisfies

\[\fitmath{F(\varphi,\eta)\le1-\frac1{4k_*^2},
\qquad k_*=\max\{k,5\}.}\]

\textbf{Proof.} The source is 2-uniform by the preceding argument, and the target is 1-uniform by Lemma 3. Suppose that

\[\fitmath{\partial(\varphi,\eta)\le\frac1{\sqrt{4k_*^2-1}}.}\]

For \(k_*=5\), Theorem 7 and the triangle inequality imply

\[\fitmath{\begin{aligned}
d_{\mathrm{LU}}(\eta,\psi)
&\le\frac1{\sqrt{99}}+\frac1{\sqrt{15}}\\
&<\frac{359}{1000}
<\sqrt{2-2\sqrt{7/8}}.
\end{aligned}}\]

The strict numerical margin follows, for example, from

\[\fitmath{\frac1{\sqrt{99}}<\frac{1006}{10000},
\qquad
\frac1{\sqrt{15}}<\frac{2583}{10000},}\]

and

\[\fitmath{\left(1-\frac12\left(\frac{359}{1000}\right)^2\right)^2
>\frac78.}\]

For \(k_*\ge6\), the inequality

\[\fitmath{\frac1{\sqrt{4k_*^2-1}}<\frac{18}{35k_*}}\]

is equivalent to \(71k_*^2>324\). The small-error estimate of Theorem 7 therefore gives

\[\fitmath{\begin{aligned}
d_{\mathrm{LU}}(\eta,\psi)
&\le\frac{1+\sqrt{5k_*/3}}{\sqrt{4k_*^2-1}}\\
&\le\frac{1+\sqrt{10}}{\sqrt{143}}
<\frac{359}{1000}.
\end{aligned}}\]

For the middle inequality, divide numerator and denominator by \(k_*\): the numerator then decreases with \(k_*\), and the denominator increases.

Both cases contradict Theorem 8. Thus the assumed upper bound on \(\partial(\varphi,\eta)\) is impossible.

The function \(s\mapsto s-s^2/4\) is strictly increasing on \([0,2]\). Applying (1) with \(M_0=4k_*^2\) gives

\[\fitmath{1-F(\varphi,\eta)>
\frac1{M_0-1}-\frac1{4(M_0-1)^2}
>\frac1{M_0}.}\]

This proves the stated bound.

\section{The even-modulus obstruction}

For fixed even \(N\) and positive \(m\), Diao \cite[Appendix B]{DiaoSpectrum} proved that neither \(X^{2m}\) nor \(Y^m\) lies in the closure of the restrictions of the other. We recall the parity argument and combine it with the estimates of Section 5 to obtain a common numerical bound for every \(N,m\) in this range.

\subsection{A criterion for a subgroup code representative}

We first characterize when a stabilizer satisfying (4) is locally unitarily equivalent to some subgroup code state of the same local dimensions. The target alphabet groups and code are not fixed in advance.

\textbf{Proposition 10.} A stabilizer state with label group \(M\) satisfying (4) is locally unitarily equivalent to a same-format finite abelian subgroup code state if and only if there are group endomorphisms \(P_i:P(B_i)\to P(B_i)\) such that, for \(P=\bigoplus_iP_i\),

\[\fitmath{P_i^2=P_i,
\qquad
P(M)\subseteq M,}\]

and, for every party \(i\) and every \(u,v\in P(B_i)\),

\[\fitmath{\Omega_i(P_i u,v)\Omega_i(u,P_i v)=\Omega_i(u,v).}\tag{5}\]

\textbf{Proof.} Suppose the target label group is \(C\oplus C^\perp\). On its local label group, the projection

\[\fitmath{p_i(a,\chi)=(a,1)}\]

is idempotent, satisfies (5) with the target commutation factor, and preserves the global target label group when applied at all parties. Theorem 8 applied to an exact equivalence gives the local commutation-preserving label isomorphisms \(\Theta_i\). Pulling the projections back by \(P_i=\Theta_i^{-1}p_i\Theta_i\) proves necessity.

Conversely, suppose such endomorphisms exist. Set

\[\fitmath{H_i=\operatorname{im}P_i,
\qquad
K_i=\ker P_i.}\]

Idempotence gives \(P(B_i)=H_i\oplus K_i\). Substitution in (5) of two elements both in the image, or both in the kernel, shows that each subgroup is isotropic: its internal commutation factors are all one.

The pairing between \(H_i\) and \(K_i\) is nondegenerate in both variables. For example, an element of \(H_i\) commuting with \(K_i\) already commutes with \(H_i\), and hence with the entire local label group. It must be zero. Thus each subgroup embeds into the character group of the other. They have equal order, necessarily \(|B_i|\).

The map

\[\fitmath{h+z\longmapsto(h,\chi_z),
\qquad
\chi_z(h')=\Omega_i(z,h'),}\]

for \(h,h'\in H_i\) and \(z\in K_i\), is a commutation-preserving isomorphism to \(P(H_i)\).

Since \(P(M)\subseteq M\),

\[\fitmath{M=P(M)\oplus(1-P)M.}\]

In the new labels, put \(C=P(M)\le\prod_iH_i\). Global commutativity implies \((1-P)M\subseteq C^\perp\). The equality \(|M|=\prod_i|H_i|\) forces equality of their orders, so \(M\) becomes \(C\oplus C^\perp\).

The lifting construction in Theorem 8, which applies to any such commutation-preserving isomorphism, gives a local unitary equivalence with \(T_C\).

\subsection{Endomorphisms of the five-cycle label group}

Return to the label group (3) of \(X^m\). Every additive endomorphism of \(R^m\oplus R^m\) is \(R\)-linear, since the scalar action is repeated integer addition. Write

\[\fitmath{P_i=
\begin{pmatrix}
A_i&B_i\\
C_i&D_i
\end{pmatrix}.}\]

The condition \(P(M)\subseteq M\) says that, for all independent variables \(x_i\in R^m\),

\[\fitmath{\begin{aligned}
C_ix_i+D_i(x_{i-1}+x_{i+1})
&=A_{i-1}x_{i-1}+B_{i-1}(x_{i-2}+x_i)\\
&\quad+A_{i+1}x_{i+1}+B_{i+1}(x_i+x_{i+2}).
\end{aligned}}\]

The five indices \(i-2,i-1,i,i+1,i+2\) are distinct. Comparing the coefficients of \(x_{i-2}\) and \(x_{i+2}\) gives

\[\fitmath{B_{i-1}=B_{i+1}=0.}\]

It follows that all \(B_i\) vanish. Comparing the remaining coefficients gives

\[\fitmath{C_i=0,
\qquad
D_i=A_{i-1}=A_{i+1}.}\]

Steps of length two traverse the whole five-cycle. Hence there is a single matrix \(A\in R^{m\times m}\) such that

\[\fitmath{P_i=\operatorname{diag}(A,A)
\quad\text{for every }i.}\]

No field elimination or invertibility assumption has been used.

Substitute these endomorphisms into (5) with \(u=(0,z)\) and \(v=(x,0)\). Formula (3) implies

\[\fitmath{\omega_N^{z^{\mathsf T}(A^{\mathsf T}+A)x}
=\omega_N^{z^{\mathsf T}x}
\qquad\text{for all }x,z\in R^m.}\]

Therefore

\[\fitmath{A+A^{\mathsf T}=I_m\pmod N.}\]

Its diagonal entries would satisfy \(2A_{jj}=1\pmod N\), which is impossible for even \(N\) and \(m\ge1\). This is the diagonal obstruction of \cite[Appendix B]{DiaoSpectrum}. It arises even before using idempotence.

By Proposition 10 and Theorem 8, for every same-format finite abelian subgroup code state \(T_C\),

\[\fitmath{\max_{U_0,\ldots,U_4}
F\left(\left(\bigotimes_iU_i\right)X^m,T_C\right)
\le\frac78.}\tag{6}\]

This local unitary gap requires no rank assumption on the target.

\subsection{The filtering gap in both directions}

\textbf{Proof of Theorem 1.} Theorem 5 recalls the spectral and catalytic identities of \cite[Theorem 4.1 and Corollary 3.5]{DiaoSpectrum}. For the forward filtering assertion, Lemma 4 supplies (4), and the parity obstruction excludes local unitary equivalence with any same-format subgroup code. If the target has full-rank one-party reductions, Corollary 9 gives

\[\fitmath{\sup_{\substack{A=\bigotimes_i A_i\\ AX^m\ne0}}
\frac{|\langle T_C,AX^m\rangle|^2}{\|AX^m\|_2^2}
\le\frac{99}{100}.}\]

For the reverse assertion, suppose first that \(T_C\) is not 2-uniform. By Lemma 3, some two-party reduction has rank at most \(D^2/2\). Filtering cannot increase this cut rank, whereas the corresponding reduction of \(X^m\) is maximally mixed in dimension \(D^2\). The cut-rank overlap bound gives squared fidelity at most \(1/2\).

If \(T_C\) is 2-uniform, apply Theorem 7 with source \(T_C\) and reference state \(X^m\). The local unitary orbit distance is symmetric, so (6) supplies exactly the lower bound on that distance used in the \(k_*=5\) case of Corollary 9. The same argument gives squared fidelity at most \(99/100\).

Finally, choose \(m=8t\) and take the product code \(C=L_N^{4t}\), grouped by party. Its state is \(Y^{4t}\), its local dimension is \((N^2)^{4t}=N^{8t}\), and its one-party and two-party reductions are maximally mixed. This proves the matched-copy assertions in both directions.

In particular, every such normalized output has phase-adjusted distance at least

\[\fitmath{\sqrt{2-2\sqrt{99/100}}}\]

from the matched target. No sequence of filters at the same resource count can converge to the target in vector norm.

\subsection{Why the scope of the gap matters}

For \(D=N^m\), consider the diagonal subgroup code

\[\fitmath{\mathrm{GHZ}_D
=D^{-1/2}\sum_{j=1}^D|j,j,j,j,j\rangle.}\]

All its one-party reductions are maximally mixed. Its rank across any two-party versus three-party cut is \(D\), whereas that of \(X^m\) is \(D^2\). A fixed nontrivial cut rank is itself an ordinary spectral point: restriction is rank-monotone, tensor products multiply ranks, and direct sums add them. Thus the extension of the filtering gap to arbitrary full-rank subgroup codes cannot extend to spectral equality.

Conversely, if \(C=\{0\}\), the code state is a product vector. The computational-basis amplitudes of \(X^m\) are nonzero, so rank-one local maps can output that vector exactly. This excludes a forward filtering gap for arbitrary rank-deficient targets.

\section{Exact conversion at every copy number}

Diao \cite[Theorem E.5 and Corollary E.6]{DiaoSpectrum} established conversions with bounded overhead and the exact asymptotic rates. At equal local dimensions, \cite[Appendix B]{DiaoSpectrum} rules out even arbitrarily close conversion for fixed parameters. We now construct restrictions at the first admissible integer beyond equality in each direction. The uniform bound from Section 6 will show that these same thresholds govern squared fidelity strictly above \(99/100\).

\subsection{A matrix description of five-cycle phase tensors}

For a symmetric matrix \(S\in R^{r\times r}\), define

\[\fitmath{\mathcal G(S)=N^{-5r/2}
\sum_{x_0,\ldots,x_4\in R^r}
\omega_N^{\sum_i x_i^{\mathsf T}Sx_{i+1}}
|x_0,\ldots,x_4\rangle.}\]

Regrouping registers gives

\[\fitmath{\mathcal G(S\oplus T)
\simeq_{\mathrm{LU}}\mathcal G(S)\otimes\mathcal G(T).}\]

Let

\[\fitmath{J=\begin{pmatrix}0&1\\1&0\end{pmatrix}.}\]

Applying a Fourier transform to the second register at each party of \(Y\) yields

\[\fitmath{X=\mathcal G([1]),
\qquad
\overline X=\mathcal G([-1]),
\qquad
Y\simeq_{\mathrm{LU}}\mathcal G(J).}\]

Indeed, the Fourier contribution to the exponent is \(\sum_i b_i(a_{i-1}+a_{i+1})\), which is the edge sum for \(J\).

Suppose \(T\in R^{s\times s}\) is symmetric and matrices \(M_i\in R^{r\times s}\) are injective as maps on \(R^s\), with

\[\fitmath{M_i^{\mathsf T}SM_{i+1}=T
\qquad(0\le i<5).}\tag{7}\]

Then \(\mathcal G(S)\ge\mathcal G(T)\). At party \(i\), retain exactly the basis vectors of the form \(|M_i y\rangle\), map each to \(|y\rangle\), and send all remaining basis vectors to zero. The output is \(N^{-5(r-s)/2}\mathcal G(T)\), whose nonzero scalar can be absorbed into one local map.

If \(T\) is invertible over \(R\), (7) itself implies injectivity: \(M_i y=0\) gives \(Ty=M_{i-1}^{\mathsf T}SM_i y=0\).

The five-cycle has a proper three-coloring, for example \(1,2,1,2,3\) in cyclic order. It therefore suffices to construct three matrices with the desired cross-product for every pair of distinct colors. All the matrix identities below hold over the integers, so they remain valid modulo every \(N\).

\subsection{Three elementary restrictions}

For the first restriction, take

\[\fitmath{u_1=\binom10,
\qquad
u_2=\binom01,
\qquad
u_3=\binom11.}\]

For any distinct \(i,j\), one has \(u_i^{\mathsf T}Ju_j=1\). Hence (7) gives

\[\fitmath{Y\ge X.}\]

The tensor \(Y\) is real, so conjugating the local maps also gives \(Y\ge\overline X\).

For the second restriction, take

\[\fitmath{M_1=
\begin{pmatrix}1&0\\0&1\\0&0\end{pmatrix},
\quad
M_2=
\begin{pmatrix}0&1\\1&0\\1&-1\end{pmatrix},
\quad
M_3=
\begin{pmatrix}0&1\\1&0\\-1&1\end{pmatrix}.}\]

Their cross-products satisfy \(M_i^{\mathsf T}M_j=J\) for \(i\ne j\). In particular, the cross-product of the last two matrices has diagonal entries \(1-1=0\) and off-diagonal entries \(1\). Since \(J\) is invertible, (7) gives

\[\fitmath{X^3\ge Y,
\qquad
\overline X^{\,3}\ge Y.}\]

For the third restriction, let \(J_4=J\oplus J\), and define

\[\fitmath{A=
\begin{pmatrix}
1&0&1\\
0&-1&-1\\
0&0&1\\
0&0&1
\end{pmatrix},
\qquad
u=\begin{pmatrix}-1\\1\\0\\-1\end{pmatrix},
\qquad
v=\begin{pmatrix}-1\\1\\-1\\0\end{pmatrix}.}\]

With \(\mathbf1=(1,1,1)^{\mathsf T}\), set

\[\fitmath{B=A+u\mathbf1^{\mathsf T},
\qquad
C=A+v\mathbf1^{\mathsf T}.}\]

The relevant products are

\[\fitmath{\begin{aligned}
A^{\mathsf T}J_4A&=I_3-\mathbf1\mathbf1^{\mathsf T},\\
A^{\mathsf T}J_4u&=A^{\mathsf T}J_4v=\mathbf1,\\
u^{\mathsf T}J_4v&=-1.
\end{aligned}}\]

Expanding the cross-products using these identities gives

\[\fitmath{A^{\mathsf T}J_4B
=A^{\mathsf T}J_4C
=B^{\mathsf T}J_4C=I_3.}\]

Thus (7) and complex conjugation give

\[\fitmath{Y^2\ge X^3,
\qquad
Y^2\ge\overline X^{\,3}.}\]

These restrictions use only local choices of retained coordinates.

\subsection{Sufficiency at arbitrary copy numbers}

\textbf{Proof of Theorem 2.} In the rest of the proof, juxtaposition denotes tensor product. Theorem 5 and its conjugate give

\[\fitmath{\begin{aligned}
X^2\overline X&\simeq_{\mathrm{LU}}XY,\\
X\overline X^{\,2}&\simeq_{\mathrm{LU}}\overline X Y,\\
X^4&\simeq_{\mathrm{LU}}\overline X^{\,4}.
\end{aligned}}\]

Together with \(X^3\ge Y\), these imply

\[\fitmath{\begin{aligned}
X^5
&\simeq_{\mathrm{LU}}X\overline X^{\,4}
\simeq_{\mathrm{LU}}Y\overline X^{\,3}
\ge Y^2,\\
X^7
&\simeq_{\mathrm{LU}}X^3\overline X^{\,4}
\simeq_{\mathrm{LU}}Y^3\overline X
\ge Y^3.
\end{aligned}}\]

In the second line, one \(\overline X\) serves successively in three applications of the conjugate-pair identity. The remaining nonzero factor can be contracted to a scalar.

For \(b=4q+r\), where \(q\ge0\) and \(0\le r\le3\), apply Theorem 5 and then the corresponding small restriction:

\[\fitmath{X^{2b+1}
=X^{8q+1}X^{2r}
\simeq_{\mathrm{LU}}Y^{4q}X^{2r+1}
\ge Y^b.}\]

For \(r=0\), contract the remaining \(X\). For \(q=0\), the displayed equivalence uses only the identity transformation on \(X\).

In the reverse direction, we already have \(Y\ge X\) and \(Y^2\ge X^3\). The identities above give

\[\fitmath{\begin{aligned}
Y^3&\ge Y\overline X^{\,3}
\simeq_{\mathrm{LU}}X^5,\\
Y^4&\ge\overline X Y^3
\simeq_{\mathrm{LU}}X^3\overline X^{\,4}
\simeq_{\mathrm{LU}}X^7.
\end{aligned}}\]

Write \(a=4q+r\) with \(1\le r\le4\). First restrict \(Y^r\) to \(X^{2r-1}\). This leaves at least one \(X\), which permits the inverse of the catalytic identity:

\[\fitmath{Y^a\ge Y^{4q}X^{2r-1}
\simeq_{\mathrm{LU}}X^{8q+2r-1}.}\]

We have proved

\[\fitmath{X^{2b+1}\ge Y^b,
\qquad
Y^a\ge X^{2a-1}}\]

for all positive \(a,b\). Extra input copies can always be contracted to nonzero scalars. This proves sufficiency in both directions.

\subsection{Necessity, including approximate restrictions}

If \(a<2b\), the one-party cut rank of every filtered output of \(X^a\) is at most \(N^a\), while \(Y^b\) has a maximally mixed one-party marginal of dimension \(N^{2b}\). Thus

\[\fitmath{F_A(X^a,Y^b)\le N^{a-2b}\le\frac12.}\]

When \(a=2b\), the forward filtering assertion of Theorem 1 gives the bound \(99/100\).

Likewise, if \(2a<b\), the rank comparison gives

\[\fitmath{F_A(Y^a,X^b)\le N^{2a-b}\le\frac12.}\]

When \(2a=b\), the reverse filtering assertion of Theorem 1 gives the bound \(99/100\).

The necessary conditions for squared fidelity strictly above \(99/100\) are therefore exactly the sufficient conditions for exact restriction. This proves Theorem 2.

\subsection{Rates and the odd-modulus case}

For fixed \(N\), define the exact rate from \(U\) to \(V\) as the supremum of

\[\fitmath{\liminf_{a\to\infty}\frac{b_a}{a}}\]

over sequences of nonnegative integers \(b_a\) with \(U^a\ge V^{b_a}\). An empty power is the tensor unit. The approximate rate instead requires a sequence of local linear maps with nonzero outputs whose normalized squared fidelities with \(V^{b_a}\) tend to one. Neither definition includes a catalyst.

The exact rates \(1/2\) and \(2\) are the specialization of \cite[Corollary E.6]{DiaoSpectrum} to \(X\) and its label code \(Y\). We recover them directly from the finite-copy optima and treat approximation in the same calculation.

For even \(N\), Theorem 2 gives the maximum exact output counts

\[\fitmath{\left\lfloor\frac{a-1}{2}\right\rfloor
\quad\text{and}\quad
2a-1}\]

in the forward and reverse directions, respectively. Every approximate sequence eventually has squared fidelity strictly above \(99/100\), so its positive output counts obey the same eventual bounds. This proves the rates stated in the introduction.

As in \cite[Appendix C]{DiaoSpectrum}, for odd \(N\ge3\) the element \(2\) is invertible in \(R\). At each party, use the change of variables from \cite[Appendix C]{DiaoSpectrum},

\[\fitmath{r=x+\frac12y,\qquad s=x-\frac12y.}\]

Its inverse is \(x=(r+s)/2,\ y=r-s\). The exponent becomes

\[\fitmath{Q(r)-Q(s)
=\sum_i(x_i y_{i+1}+y_i x_{i+1}),}\]

which is precisely the exponent defining \(\mathcal G(J)\). Hence

\[\fitmath{X\otimes\overline X\simeq_{\mathrm{LU}}Y.}\]

Together with four-copy conjugate reversal, this gives \(X^8\simeq_{\mathrm{LU}}Y^4\), and therefore the same equivalence at every positive block power. The parity distinction is essential.

For \(N=2\), the obstruction reduces directly to \(0=1\) in a diagonal equation. For \(N=1\), all the states are product states. Zero-copy comparisons also give the tensor unit and admit no positive gap.

\section{Product reweighting of pairwise independent distributions}

We now prove the probability estimate underlying Theorem 7. The result is independent of tensor spectral theory.

For probability distributions \(p,q\) on a finite set, use the Hellinger distance without a factor of \(1/\sqrt2\):

\[\fitmath{h(p,q)=\left(\sum_z(\sqrt{p(z)}-\sqrt{q(z)})^2\right)^{1/2}.}\]

For every stochastic kernel \(K\), Cauchy--Schwarz gives

\[\fitmath{\sqrt{(Kp)(y)(Kq)(y)}
\ge\sum_z K(y\mid z)\sqrt{p(z)q(z)}.}\]

Summing and using \(h(p,q)^2=2-2\sum_z\sqrt{p(z)q(z)}\) shows that stochastic relabeling, in particular taking marginals, does not increase Hellinger distance.

\textbf{Theorem 11.} Let \(k\ge1\), and let \(p\) be a probability distribution on a product of nonempty finite sets \(\prod_{i=1}^k\mathcal X_i\). Suppose its coordinates are pairwise independent:

\[\fitmath{p_{ij}=p_i\otimes p_j\qquad(i\ne j).}\]

Let \(w_i:\mathcal X_i\to[0,\infty)\) be finite-valued functions, and define

\[\fitmath{q(z)=\frac{p(z)\prod_iw_i(z_i)}
{\mathbb E_p\prod_iw_i},}\tag{8}\]

with strictly positive denominator. Let \(r\) be any joint distribution satisfying \(r_i=p_i\) for all \(i\).

Put

\[\fitmath{\begin{aligned}
H_0&=h(p,q),&
D_h^2&=\sum_i h(p_i,q_i)^2,\\
d&=h(q,r),&
k_*&=\max\{k,5\},\\
\epsilon&=\min\left\{d,\frac52D_h\right\}.
\end{aligned}}\]

Then

\[\fitmath{H_0\le\frac{35\sqrt2}{18}k_*\epsilon.}\]

If \(\epsilon<18/(35k_*)\), then

\[\fitmath{H_0\le\sqrt{\frac{5k_*}{3}}\,\epsilon.}\]

For \(1\le k\le5\),

\[\fitmath{\epsilon\le\frac1{\sqrt{99}}
\quad\Longrightarrow\quad
H_0\le\frac1{\sqrt{15}}.}\]

The distribution \(p\) may have structural zeros. The tilted distribution \(q\) need not be pairwise independent, and \(r\) need not be supported on the support of \(p\).

The two separate global consequences are

\[\fitmath{H_0\le\frac{175\sqrt2}{36}k_*D_h,
\qquad
H_0\le\frac{35\sqrt2}{18}k_*d.}\]

The proof uses a centered, asymmetrically truncated version of the logarithmic weights. The main difficulty is to control weights far below the truncation threshold. The normalization of the tilted distribution supplies the sign needed for that control.

\subsection{A continuous family of centered truncations}

\textbf{Proof.} First suppose all weights are strictly positive. If \(k<5\), append \(5-k\) one-letter coordinates with weight one to all three distributions. This changes none of the distances and preserves pairwise independence. Write \(k\) for the padded number of coordinates, so \(k\ge5\).

In this proof logarithms are natural. Let

\[\fitmath{c=-\ln\mathbb E_p\prod_iw_i,
\qquad
t_i=\ln w_i,
\qquad
R=c+\sum_i t_i(z_i).}\]

The function \(R\) is defined on the full product space and agrees with \(\ln(q/p)\) on the support of \(p\). Write \(\mathbb E\) for expectation under \(p\).

Set \(a=6/k\). For \(0\le\tau\le1\), choose centers \(\mu_i(\tau)\) such that

\[\fitmath{v_i=\operatorname{clip}_{[-a,8]}(\tau t_i-\mu_i),
\qquad
\mathbb Ev_i=0,}\]

where \(\operatorname{clip}_{[l,h]}(x)=\max\{l,\min\{x,h\}\}\).

These centers can be chosen continuously. Take the least center making the clipped expectation nonpositive. The expectation is a continuous, nonincreasing function of the center and changes from positive to negative, so the chosen value gives expectation zero. If the input function changes in uniform norm by at most \(\delta\), shifting the old center by \(\pm\delta\) bounds the new least center from both sides. The chosen center thus changes by at most \(\delta\).

Define

\[\fitmath{\begin{aligned}
m&=\tau c+\sum_i\mu_i,&
S&=m+\sum_i v_i,\\
\sigma^2&=\sum_i\mathbb Ev_i^2,&
y^2&=\mathbb ES^2=m^2+\sigma^2.
\end{aligned}}\]

The last identity uses only centering and pairwise independence. At \(\tau=0\), all the \(v_i,m,y\) vanish. The parameter \(\tau\) changes only the test functions, never \(q,r\), or \(\epsilon\).

\subsection{Separating the lower and upper tails}

For \(\tau>0\), write

\[\fitmath{\begin{aligned}
u_i&=\tau t_i-\mu_i,\\
b_i&=1-\exp\left(\frac{\min(u_i+a,0)}{\tau}\right),\\
\alpha&=\prod_i(1-b_i),&
B&=1-\alpha,\\
P&=\sum_i\mathbb Eb_i,&
\beta&=\mathbb EB.
\end{aligned}}\]

Here \(0\le b_i<1\). Since

\[\fitmath{u_i-v_i=\min(u_i+a,0)+(u_i-8)_+,}\]

the upper-tail remainder

\[\fitmath{z=\alpha e^{S/\tau}
\left(\exp\left(\frac1\tau\sum_i(u_i-8)_+\right)-1\right)}\]

satisfies

\[\fitmath{e^R=\alpha e^{S/\tau}+z,
\qquad z\ge0.}\tag{9}\]

The remainder is nonzero only if some \(u_i>8\).

The elementary two-term union bounds give

\[\fitmath{0\le\sum_i b_i-B\le\sum_{i<j}b_ib_j.}\]

Taking expectations, using pairwise independence and then the bound on the sum of pairwise products of nonnegative numbers with fixed sum, yields

\[\fitmath{0\le P-\beta
\le\sum_{i<j}(\mathbb Eb_i)(\mathbb Eb_j)
\le\frac{k-1}{2k}P^2.}\tag{10}\]

There is no clipping near \(\tau=0\), so \(P\) extends continuously by \(P(0)=0\).

For now, work in the region

\[\fitmath{y\le\frac{3a}{5},
\qquad
P\le\frac{3a}{40}.}\tag{11}\]

We will prove by continuity that the whole path stays in this region when the comparison distance is small.

Since \(a\le6/5\) and \(ka=6\),

\[\fitmath{S\ge-6-\frac{3a}{5}\ge-\frac{168}{25}.}\tag{12}\]

Whenever the upper truncation occurs,

\[\fitmath{S\ge8-(k-1)a-\frac{3a}{5}\ge2.}\]

Define the signed lower-tail contribution

\[\fitmath{J=-\mathbb E BS.}\]

On the event \(b_i>0\), one has \(v_i=-a\). Every other \(v_j\) is independent of \(b_i\) and centered. Consequently,

\[\fitmath{-\mathbb E\left(\sum_i b_i\right)S=(a-m)P.}\]

Using \(S\ge m-ka\), we obtain

\[\fitmath{\begin{aligned}
J
&=(a-m)P+\mathbb E\left(\sum_i b_i-B\right)S\\
&\ge aP-m\beta-ka(P-\beta).
\end{aligned}}\]

The normalization \(\mathbb Ee^R=1\) is decisive here. By (9) and \(e^v\ge1+v\),

\[\fitmath{1\ge\mathbb E\alpha e^{S/\tau}
\ge1-\beta+\frac{m+J}{\tau}.}\]

Thus \(m\le\tau\beta-J\le\beta-J\). Substitution in the preceding inequality gives

\[\fitmath{J(1-\beta)
\ge aP-\beta^2-ka(P-\beta).}\tag{13}\]

By (10) and \(ka=6\), the right side is at least \(aP-4P^2\). In the region (11), we have \(\beta\le P\le9/100\) and \(4P^2\le3aP/10\). Therefore

\[\fitmath{J\ge\frac7{10}aP.}\tag{14}\]

We also need a second-moment bound on the lower tail. Conditional on coordinate \(z_i\), when \(b_i>0\),

\[\fitmath{S=m-a+\sum_{j\ne i}v_j.}\]

The conditional mean of the last sum is zero. Pointwise Cauchy--Schwarz and the independence of each \(v_j^2\) from \(z_i\) give

\[\fitmath{\mathbb E\left[
\left(\sum_{j\ne i}v_j\right)^2\middle|z_i
\right]\le(k-1)\sigma^2.}\]

No conditional pairwise independence is needed. Hence

\[\fitmath{\begin{aligned}
\mathbb E BS^2
&\le\sum_i\mathbb E b_iS^2\\
&\le\big((a-m)^2+(k-1)\sigma^2\big)P\\
&\le\left(\frac{11}{5}a+\frac{54}{25}\right)aP\\
&\le\frac{24}{5}aP.
\end{aligned}}\tag{15}\]

For the penultimate inequality, use \(|m|,\sigma\le3a/5\) to bound the coefficient by

\[\fitmath{\left(\frac{64}{25}+\frac{9(k-1)}{25}\right)a^2
=\left(\frac{11}{5}a+\frac{54}{25}\right)a.}\]

The last inequality in (15) uses \(a\le6/5\).

\subsection{A test function for both comparison distances}

Consider the functions

\[\fitmath{f(s)=\frac{7s}{7+s},
\qquad
g(s)=e^sf(s)-s.}\]

For \(s\ge-168/25\), they satisfy

\[\fitmath{g(s)\ge\frac{s^2}{7},
\qquad
g(s)\ge\frac65(e^{s/2}-1)^2.}\tag{16}\]

The first inequality is strict when \(s\ne0\).

To prove this, first let \(s=-x\le0\). For \(0\le x\le168/25\), convexity of the exponential and \(e^{-84/25}<1/25\) give

\[\fitmath{e^{-x/2}\le1-\frac{x}{7},}\]

strictly except at zero. It follows that

\[\fitmath{g(-x)
=x\left(1-\frac{e^{-x}}{1-x/7}\right)
\ge x(1-e^{-x/2}).}\]

The last expression is at least \(x^2/7\), and is also at least \(2(1-e^{-x/2})^2\), since \(1-e^{-x/2}\le x/2\).

For \(s\ge0\),

\[\fitmath{g(s)=s\left(\frac{e^s}{1+s/7}-1\right)
\ge s(e^{6s/7}-1),}\]

which gives the first inequality. If \(0\le s\le2\), convexity gives

\[\fitmath{e^{s/2}-1\le s,
\qquad
e^{6s/7}-1\ge\frac{12}{7}(e^{s/2}-1),}\]

proving the second inequality. If \(s\ge2\), then

\[\fitmath{e^{-s}g(s)=f(s)-se^{-s}
\ge\frac{14}{9}-2e^{-2}>\frac65.}\]

This proves (16) on the entire required interval.

Define

\[\fitmath{K=\mathbb E_qf(S)-\mathbb E_pS,
\qquad
G=\mathbb E\alpha g(S).}\]

The signs of \(f(S)\) and \(S\) coincide, so \(0<\tau\le1\) implies

\[\fitmath{e^{S/\tau}f(S)\ge e^Sf(S).}\]

On the support of \(z\), we have \(S\ge2\) and \(f(S)\ge6/5\). Using (9),

\[\fitmath{K\ge G+J+\frac65\mathbb Ez.}\tag{17}\]

Combining (14)--(16) with (17) gives

\[\fitmath{\begin{aligned}
K
&\ge\frac17(y^2-\mathbb E BS^2)
+\frac7{10}aP+\frac65\mathbb Ez\\
&\ge\frac{y^2}{7}+\frac{aP}{70}+\frac65\mathbb Ez.
\end{aligned}}\tag{18}\]

When \(y>0\), the inequality \(K>y^2/7\) is strict, because \(\alpha>0\) and \(S\ne0\) on a set of positive \(p\)-probability.

We next derive two upper bounds for the same quantity \(K\).

Since \(f(s)=s-s^2/(7+s)\le s\),

\[\fitmath{K\le\sum_i(\mathbb E_q-\mathbb E_p)v_i.}\]

Using

\[\fitmath{q_i-p_i
=2\sqrt{p_i}(\sqrt{q_i}-\sqrt{p_i})
+(\sqrt{q_i}-\sqrt{p_i})^2,}\]

Cauchy--Schwarz across coordinates and the bound \(v_i\le8\) give

\[\fitmath{K\le2\sigma D_h+8D_h^2
\le2yD_h+8D_h^2.}\]

Together with (18), this implies

\[\fitmath{y\le(7+\sqrt{105})D_h.}\]

Substituting back,

\[\fitmath{K\le(22+2\sqrt{105})D_h^2
\le7\left(\frac52D_h\right)^2.}\]

For the second upper bound, the identities \(r_i=p_i\) imply \(\mathbb E_rS=\mathbb E_pS\), because \(S\) is a constant plus a sum of one-coordinate functions. Pointwise on the full product space,

\[\fitmath{\begin{aligned}
&Sr+7(\sqrt r-\sqrt q)^2-f(S)q\\
&\qquad=(7+S)
\left(\sqrt r-\frac7{7+S}\sqrt q\right)^2.
\end{aligned}}\]

The right side is nonnegative by (12). Summing gives \(K\le7d^2\). In particular, the argument is valid when \(r\) assigns positive mass outside the support of \(p\).

The two upper bounds combine to give

\[\fitmath{K\le7\epsilon^2.}\tag{19}\]

\subsection{Closing the continuity argument}

Assume

\[\fitmath{\epsilon<\frac{18}{35k}=\frac{3a}{35}.}\]

Throughout the region (11), inequality (19) gives \(K<9a^2/175\).

Starting continuously at \(\tau=0\), suppose the path first reaches \(y=3a/5\). Then (18) gives \(K\ge9a^2/175\), a contradiction.

If instead the path first reaches \(P=3a/40\), then (14) and (17) give

\[\fitmath{K\ge\frac{21}{400}a^2>\frac9{175}a^2,}\]

again a contradiction. Thus (11) holds up to \(\tau=1\).

At \(\tau=1\), the likelihood ratio on the support of \(p\) is \(\alpha e^S+z\). Pointwise,

\[\fitmath{(\sqrt{\alpha e^S+z}-1)^2
\le B+z+\alpha(e^{S/2}-1)^2.}\]

Indeed, \(\sqrt{\alpha e^S+z}\ge\alpha e^{S/2}\). Taking expectations and using (16) and (17),

\[\fitmath{H_0^2\le\beta+\frac56(K-J).}\tag{20}\]

Since \(\beta\le P\), \(J\ge7aP/10\), and \(7a/10\le6/5\), we obtain

\[\fitmath{H_0^2\le\frac{10}{7a}K
\le\frac{10}{a}\epsilon^2
=\frac{5k}{3}\epsilon^2.}\]

This proves the small-error bound. If \(\epsilon\ge18/(35k)\), the universal bound \(H_0\le\sqrt2\) gives

\[\fitmath{H_0\le\frac{35\sqrt2}{18}k\epsilon.}\]

The small-error estimate also implies this global estimate in its own range.

\subsection{The sharper five-coordinate bound}

Now let \(k=5\), so \(a=6/5\). The condition \(\epsilon\le1/\sqrt{99}\) lies strictly inside the small-error regime. In particular, \(P\le9/100\). Equation (10) then implies

\[\fitmath{P-\beta\le\frac25P^2,
\qquad
\beta\ge\frac{24}{25}P.}\]

Keeping the more precise terms in (13), we have

\[\fitmath{\begin{aligned}
\frac Ja(1-\beta)
&\ge P-5(P-\beta)-\frac56\beta^2\\
&=\beta(1-\beta)+\frac16\beta^2-4(P-\beta)\\
&\ge\beta(1-\beta)-\frac85\beta^2.
\end{aligned}}\]

For the last inequality, use

\[\fitmath{\frac85\left(\frac{25}{24}\right)^2-\frac16
=\frac{113}{72}<\frac85.}\]

Define

\[\fitmath{\ell(v)=v-\frac85\frac{v^2}{1-v}.}\]

It is strictly increasing on \([0,1/10]\), since

\[\fitmath{\ell'(v)=1-\frac85\frac{v(2-v)}{(1-v)^2}>0}\]

there. By the preceding lower bound on \(J\) and (19),

\[\fitmath{\ell(\beta)\le\frac Ja\le\frac Ka
\le\frac{35}{594}
<\frac{31}{525}
=\ell(1/15).}\]

It follows that \(\beta<1/15\). Using (20) and \(5/6=1/a\),

\[\fitmath{H_0^2\le\frac Ka+\frac85\frac{\beta^2}{1-\beta}
<\frac1{15}.}\]

This proves the asserted improvement for positive weights.

\subsection{Zero weights and general measurable spaces}

For finite alphabets, replace \(w_i\) by \(w_i+\delta\), then let \(\delta\downarrow0\). The normalizing denominator converges to a positive number, and the joint and marginal Hellinger distances converge. This proves the global estimate and the estimate with the open small-error condition.

For the closed five-coordinate condition, the positive-weight proof works throughout the slightly larger open interval

\[\fitmath{\epsilon<
\sqrt{\frac6{35}\ell(1/15)}
=\sqrt{\frac{62}{6125}}.}\]

Indeed,

\[\fitmath{\frac1{\sqrt{99}}
<\sqrt{\frac{62}{6125}}
<\frac{18}{175},}\]

and in this interval \((35/6)\epsilon^2<\ell(1/15)\). Thus positive approximations to a limit satisfying \(\epsilon\le1/\sqrt{99}\) eventually satisfy the improved argument. Passing to the limit gives the non-strict upper bound \(H_0\le1/\sqrt{15}\). This completes the proof of Theorem 11.

The same theorem holds on the product of finitely many arbitrary measurable spaces with their product sigma-algebra. For probability measures \(p,q\), use

\[\fitmath{h(p,q)^2
=\int\left(
\sqrt{\frac{dp}{d\nu}}-\sqrt{\frac{dq}{d\nu}}
\right)^2d\nu,}\]

where \(\nu\) is any common finite dominating measure. The change-of-density formula makes this independent of the choice of \(\nu\).

Assume pairwise independence, \(r_i=p_i\), and nonnegative finite-valued measurable weights satisfying

\[\fitmath{0<\int\prod_iw_i\,dp<\infty.}\]

Use the normalized product of the weights as \(dq/dp\). For weights bounded above and bounded away from zero, the proof applies with integrals in place of sums. The centered truncations are continuous by the same uniform-norm argument. In the proof of (15), condition on the sigma-algebra generated by the relevant coordinate; no regular conditional distributions are needed. The two upper bounds on \(K\) use densities with respect to \(p_i+q_i\) and \(q+r\), respectively. The lower bound (12) holds on the full product space.

For general weights, use

\[\fitmath{w_i^{(L,\delta)}=\min(w_i,L)+\delta.}\]

First fix \(L\) and let \(\delta\downarrow0\), then let \(L\uparrow\infty\). Bounded and monotone convergence give \(L^1\) convergence of the normalized densities. The inequality

\[\fitmath{(\sqrt x-\sqrt y)^2\le|x-y|}\]

gives joint Hellinger convergence, and contraction of total variation under taking marginals gives marginal Hellinger convergence. The preceding limiting argument applies to the thresholds as well. The order of truncation and positive approximation matters because products of only some of the original unbounded weights need not be integrable.

\section{From product weights to local filters}

\subsection{Proof of quantitative filtering rigidity}

\textbf{Proof of Theorem 7.} Write the polar decomposition of each filter as

\[\fitmath{A_i=U_iP_i,\qquad P_i\ge0.}\]

Even for a singular square matrix, the partial isometry in the polar decomposition extends to a unitary \(U_i\).

Choose an orthonormal eigenbasis for each \(P_i\), writing

\[\fitmath{P_i|z_i\rangle=\lambda_i(z_i)|z_i\rangle.}\]

Measurement of the source in the resulting product basis gives

\[\fitmath{p(z)=|\langle z|\psi\rangle|^2.}\]

By 2-uniformity,

\[\fitmath{p_i(z_i)=\frac1{d_i},
\qquad
p_{ij}(z_i,z_j)=\frac1{d_id_j}.}\]

Thus the coordinates of \(p\) are pairwise independent. Measurement of \(\varphi\) in the corresponding output basis \(U_i|z_i\rangle\) gives

\[\fitmath{q(z)=
\frac{p(z)\prod_i\lambda_i(z_i)^2}
{\mathbb E_p\prod_i\lambda_i(z_i)^2}.}\]

This is a product reweighting of the form (8).

The eigenvalues \(\lambda_i(z_i)\) are nonnegative. Therefore the corresponding nonzero coefficients of \(\varphi\) and \((\bigotimes_iU_i)\psi\) in the output basis have identical phases. If a coefficient is zero, its contribution to the squared vector distance is still the squared difference of the moduli. Consequently,

\[\fitmath{\left\|\varphi-\left(\bigotimes_iU_i\right)\psi\right\|_2
=h(p,q).}\tag{21}\]

For the marginal distances,

\[\fitmath{h(p_i,q_i)^2
=2-\frac2{\sqrt{d_i}}
\sum_j\sqrt{(\rho_i^\varphi)_{jj}},}\]

where the diagonal is taken in the output basis. Spectrally decompose \(\rho_i^\varphi\). Concavity of the square root, applied to each diagonal entry as a convex combination of eigenvalues, gives

\[\fitmath{\sum_j\sqrt{(\rho_i^\varphi)_{jj}}
\ge\operatorname{tr}\sqrt{\rho_i^\varphi}.}\]

Hence

\[\fitmath{h(p_i,q_i)\le h_i^{\mathrm q}.}\tag{22}\]

Measure the 1-uniform reference state \(\eta\) in the same output basis, obtaining a distribution \(r\). Its one-coordinate marginals equal the uniform marginals \(p_i\). The reverse triangle inequality for complex numbers, applied coordinatewise after optimizing the global phase, gives

\[\fitmath{h(q,r)\le\partial(\varphi,\eta).}\tag{23}\]

Equations (21)--(23) imply

\[\fitmath{d_{\mathrm{LU}}(\varphi,\psi)\le H_0,
\qquad
\epsilon\le\epsilon_{\mathrm q}}\]

in the notation of Theorem 11. All three estimates in Theorem 7 follow. In fact, they hold for the particular local unitaries from the polar decomposition in (21), with \(D_{\mathrm q}\) replaceable by the classical aggregate marginal deviation in that basis.

Finally, one can take \(\eta=\psi\). Using

\[\fitmath{\epsilon_{\mathrm q}\le\frac52D_{\mathrm q},
\qquad
D_{\mathrm q}\le\sqrt{k}\,h_{\max}^{\mathrm q}}\]

gives the bound without a specified reference state.

\subsection{Exact balance}

If the filtered output \(\varphi\) is itself 1-uniform, then \(D_{\mathrm q}=0\). Theorem 7 and compactness give \(\varphi\simeq_{\mathrm{LU}}\psi\).

In fact, each filter is a nonzero scalar multiple of a unitary. The support of the output marginal at party \(i\) is contained in \(\operatorname{im}A_i\), so full rank of that marginal makes \(A_i\) invertible. Equations (22) and Theorem 11 imply \(p=q\). Therefore, on the support of \(p\),

\[\fitmath{c+\sum_i\ln\lambda_i(z_i)^2=0}\]

for a constant \(c\). Taking variances and using pairwise independence gives

\[\fitmath{\sum_i\operatorname{Var}_{p_i}(\ln\lambda_i^2)=0.}\]

Each \(p_i\) is uniform on the full eigenbasis alphabet. Every \(\lambda_i\) is consequently constant.

For \(k=2,3\), the 2-uniform hypothesis on a pure state admits only trivial local dimensions. For three parties, equality of complementary ranks gives \(d_id_j=d_\ell\) for each permutation of the indices, forcing all dimensions to be one. The two-party case follows because the full state is pure.

\subsection{Why the square-root metric is necessary}

Take any five-party 2-uniform state \(\psi\) with common local dimension \(D\), for example \(X^m\). Project only the first party onto a subspace of dimension \(D-1\) and normalize the output \(\varphi\).

The other four marginals remain maximally mixed by 2-uniformity. The first marginal is a normalized projection of rank \(D-1\), so

\[\fitmath{\max_i\|\rho_i^\varphi-I/D\|_1=\frac2D.}\]

On the first-party cut, \(\varphi\) has rank \(D-1\), while every local unitary image of \(\psi\) has \(D\) equal Schmidt coefficients. The rank bound gives an upper bound of \(1-1/D\) on squared overlap, attained by the original source basis. Hence

\[\fitmath{d_{\mathrm{LU}}(\varphi,\psi)
=\sqrt{2-2\sqrt{1-1/D}}
\ge D^{-1/2}.}\]

The ratio to the trace-norm deviation diverges. In contrast, since \(I/d_i\) commutes with \(\rho_i^\varphi\),

\[\fitmath{(h_i^{\mathrm q})^2
\le\|\rho_i^\varphi-I/d_i\|_1.}\]

Theorem 7 therefore gives a square-root modulus in trace norm, and the example excludes every larger uniform H{\"{o}}lder exponent.

The unscaled Frobenius norm of the density-matrix difference cannot even provide a dimension-independent modulus tending to zero. For even \(D\), project the first party onto a subspace of dimension \(D/2\). The largest one-party Frobenius deviation is \(D^{-1/2}\), whereas the same rank argument gives

\[\fitmath{d_{\mathrm{LU}}(\varphi,\psi)=\sqrt{2-\sqrt2}.}\]

\subsection{Why one-party uniformity does not suffice}

The two-party hypothesis cannot simply be replaced by 1-uniformity in a bound uniform over source states. Consider the four-qubit state

\[\fitmath{\begin{aligned}
\psi_s
&=\sqrt{\frac{1-s}{2}}(|0000\rangle+|1111\rangle)\\
&\quad+\sqrt{\frac{s}{2}}(|0011\rangle+|1100\rangle),
\end{aligned}}\]

where \(0<s<1/4\). It is 1-uniform but not 2-uniform.

Apply positive diagonal filters at the first and third parties that multiply the amplitude of \(|a,a,b,b\rangle\) by \(2^{(b-a)/2}\). The squared norm of the unnormalized output is \(1+s/4\). Denote its normalization by \(\varphi_s\).

Distinct support words differ at two or more positions, so all one-party reductions are diagonal. For parties one and two, the output probability of one is

\[\fitmath{\frac12-\frac{3s}{8(1+s/4)},}\]

and for parties three and four it is

\[\fitmath{\frac12+\frac{3s}{8(1+s/4)}.}\]

The one-party Hellinger deviations are all \(O(s)\).

Across the cut \(\{1,3\}\mid\{2,4\}\), both states are in Schmidt-paired form. Their distances, in Frobenius norm of the flattening, to the set of matrices of rank at most two are respectively

\[\fitmath{\sqrt{s},
\qquad
\sqrt{\frac{5s/4}{1+s/4}}.}\]

To see this, projection onto the column space of a rank-two approximation can retain at most the sum of the two largest squared singular values. In a left singular-vector basis, the diagonal entries of the projection are in \([0,1]\) and sum to at most two. Retaining the two largest singular values attains this bound. For \(s<1/4\), the two smaller squared coefficients of the unnormalized output are \(s\) and \(s/4\).

Distance to a fixed set is 1-Lipschitz, and the rank-two set is invariant under unitaries on the two sides of the cut. Thus

\[\fitmath{d_{\mathrm{LU}}(\varphi_s,\psi_s)
\ge\left(\sqrt{\frac54}-1+o(1)\right)\sqrt{s}.}\]

This cannot be bounded linearly by the \(O(s)\) marginal deviations. The example keeps both the number of parties and their local dimensions fixed while varying the source.

\section{Recovering exact stabilizer labels from high overlap}

We now prove Theorem 8. There are three steps. Minimal supports force all parties on a given support to select a common target label. A quantitative argument with angles shows that the selection is a group homomorphism. Character averaging then recovers the exact commutation factors.

\subsection{Orthogonal expansions on minimal supports}

\textbf{Proof of Theorem 8.} Write

\[\fitmath{\xi=\left(\bigotimes_iU_i\right)\psi,
\qquad
F=F(\xi,\eta)>\frac78.}\]

Fix \(J\in\mathcal J\). Every proper subset \(K\subsetneq J\) has source reduction \(I/d_K\). The target reduction has rank \(d_K/|M'[K]|\) by Lemma 3. Projecting onto the target reduced support gives

\[\fitmath{F\le\frac1{|M'[K]|}.}\]

Thus \(M'[K]=\{0\}\) for every proper subset \(K\) of \(J\). In particular, the projection from \(M'[J]\) to any one-party label group at a party of \(J\) is injective: two labels with the same projection would have difference supported on a proper subset.

Let \(G_J=M[J]\). For \(u\in G_J\), define the local source operators without their global stabilizer phase by

\[\fitmath{A_j(u)=U_jW_j(\pi_j u)U_j^*,
\qquad j\in J.}\]

For \(v\in M'[J]\), define

\[\fitmath{c_j(u,v)=\frac1{d_j}
\left|\operatorname{tr}\bigl(W'_j(\pi_jv)^*A_j(u)\bigr)\right|.}\]

The injectivity just proved and orthogonality of the target Weyl basis imply

\[\fitmath{\sum_{v\in M'[J]}c_j(u,v)^2\le1.}\tag{24}\]

Put

\[\fitmath{L_J(u)=\sum_{v\in M'[J]}\prod_{j\in J}c_j(u,v).}\]

Let \(S_\xi(u)\) denote the conjugated, phased source stabilizer fixing \(\xi\). The target reduction on \(J\) can be written as

\[\fitmath{\rho_J^\eta=\frac1{d_J}\sum_{v\in M'[J]}S'_J(v)^*,}\]

because \(S'_J(v)^*=S'_J(-v)\). Pairing it with the local tensor factors of \(S_\xi(u)\), factoring the traces, and taking absolute values gives

\[\fitmath{|\langle\eta,S_\xi(u)\eta\rangle|\le L_J(u).}\]

After a global phase adjustment, write

\[\fitmath{\eta=\sqrt F\,\xi+\sqrt{1-F}\,\xi^\perp}\]

with \(\xi^\perp\) a unit vector orthogonal to \(\xi\) when \(F<1\). A unitary fixing \(\xi\) preserves its orthogonal complement. Hence

\[\fitmath{|\langle\eta,S_\xi(u)\eta\rangle|\ge2F-1.}\]

Moreover, averaging the stabilizers over \(G_J\) gives a projection whose image contains \(\xi\). Its expectation in \(\eta\) is at least \(F\). We conclude that

\[\fitmath{L_J(u)\ge2F-1>\frac34\quad(u\in G_J),
\qquad
\mathbb E_{u\in G_J}L_J(u)\ge F,}\tag{25}\]

where the group average is uniform.

\subsection{A common dominant label}

For any fixed party \(j\in J\), extract its largest coefficient from the defining sum for \(L_J(u)\). Apply Cauchy--Schwarz to two other parties and bound all further coefficients by one. Since \(|J|\ge3\), (24) gives

\[\fitmath{L_J(u)\le\max_v c_j(u,v)\le1.}\tag{26}\]

Each party therefore has a coefficient larger than \(3/4\), and (24) makes it unique. Its square exceeds \(1/2\), so it is also the unique largest coefficient in the complete target Weyl basis.

We must show that the maximizing label \(v\) is the same at every party. Suppose two parties have different maximizers. Let \(p_v,q_v\) be their squared coefficient lists and \(P_0,Q_0>1/2\) their respective maxima. The entry of \(q\) at the maximizing position of \(p\) is at most \(1-Q_0\). Bounding all other entries of \(q\) by \(Q_0\), we get

\[\fitmath{\sum_vp_vq_v
\le P_0(1-Q_0)+(1-P_0)Q_0
<\frac12.}\]

Cauchy--Schwarz with a third party then gives \(L_J(u)<1/\sqrt2\), contradicting (25). Thus there is a unique common selected label

\[\fitmath{\lambda_J(u)\in M'[J].}\]

\subsection{The selected labels form a homomorphism}

For unitaries on a \(d\)-dimensional space, use the projective Hilbert--Schmidt angle

\[\fitmath{\angle(A,B)=\arccos\frac{|\operatorname{tr}(A^*B)|}{d}.}\]

This is the unit-sphere angular distance in matrix space minimized over scalar phases. It satisfies the triangle inequality and is invariant under left and right unitary multiplication. Distinct Weyl labels have angle \(\pi/2\).

For \(u\in G_J\), let

\[\fitmath{\theta_j(u)=\arccos c_j(u,\lambda_J(u)),
\qquad
\theta(u)=\frac1{|J|}\sum_{j\in J}\theta_j(u).}\]

All the individual angles are less than \(\pi/4\) by (25) and (26).

Separate the selected term from the rest in \(L_J(u)\). After removal of the selected term, the squared norm of each coefficient list is at most \(\sin^2\theta_j(u)\). Cauchy--Schwarz on two lists, and the bound of each remaining maximum by its list norm, give

\[\fitmath{L_J(u)\le
\prod_{j\in J}\cos\theta_j(u)
+\prod_{j\in J}\sin\theta_j(u).}\]

Concavity of \(\log\cos\) and \(\log\sin\) on the relevant open intervals, with a continuous limit at zero, now implies

\[\fitmath{L_J(u)\le g_0(\theta(u)),
\qquad
g_0(x)=\cos^3x+\sin^3x.}\tag{27}\]

Here we also used \(|J|\ge3\).

The function \(g_0\) is decreasing on \([0,\pi/4]\), and

\[\fitmath{g_0(3\pi/16)<\frac34,
\qquad
g_0(\pi/8)<\frac78.}\tag{28}\]

For explicit verification, if \(v=\sin x\cos x\), then \(g_0(x)^2=1-3v^2+2v^3\). This expression decreases for \(0\le v\le1/2\). At \(x=3\pi/16\), one has \(v>23/50\), and at \(x=\pi/8\), one has \(v>1/3\). Substitution gives the two inequalities.

By (25) and (27),

\[\fitmath{\theta(u)<3\pi/16.}\tag{29}\]

Call an ordered pair \((x,y)\) bad if

\[\fitmath{\lambda_J(x)-\lambda_J(y)\ne\lambda_J(x-y).}\]

By injectivity of the target projections, a bad pair gives distinct target Weyl labels at every party of \(J\). The source operators satisfy \(A_j(x)A_j(y)^*\) equal to \(A_j(x-y)\) up to phase. The angular triangle inequality therefore gives

\[\fitmath{\theta_j(x)+\theta_j(y)+\theta_j(x-y)\ge\frac\pi2.}\]

Averaging over parties and using (29),

\[\fitmath{\theta(x)+\theta(y)>\frac{5\pi}{16}.}\]

In particular, both angles exceed \(\pi/8\). On the interval \([\pi/8,3\pi/16]\),

\[\fitmath{g_0''(x)=3(\cos x+\sin x)(3\sin x\cos x-1)\ge0.}\]

The function is thus convex there and lies below the chord joining its endpoint values. This chord is decreasing. Since the sum of the two angles exceeds the sum of the two endpoints, (27) and (28) imply that every bad pair satisfies

\[\fitmath{L_J(x)+L_J(y)
\le g_0(\pi/8)+g_0(3\pi/16)
<\frac{13}{8}.}\tag{30}\]

Suppose \(\lambda_J\) is not a homomorphism. Choose \(u,v\) with

\[\fitmath{\lambda_J(u+v)\ne\lambda_J(u)+\lambda_J(v).}\]

For each \(t\in G_J\), at least one of the three ordered pairs

\[\fitmath{(t+u,t),\qquad
(t+u+v,t+u),\qquad
(t+u+v,t)}\]

is bad. Otherwise, adding the first two difference identities and comparing with the third gives the excluded homomorphism identity.

Using (30) for a bad pair and \(L_J\le1\) for the remaining element yields

\[\fitmath{L_J(t)+L_J(t+u)+L_J(t+u+v)<\frac{21}{8}.}\]

Averaging over \(t\) gives \(\mathbb E_tL_J(t)<7/8\), contrary to (25). We have proved that

\[\fitmath{\lambda_J:G_J\longrightarrow M'[J]}\]

is a group homomorphism.

\subsection{Recovering exact commutation factors}

Fix a party \(i\) and two generating supports \(J,K\) containing \(i\), allowing \(J=K\). Fix \(x\in M[J]\), and put

\[\fitmath{A=A_i(x),
\qquad
\alpha=\pi_i\lambda_J(x).}\]

For \(y\in M[K]\), write

\[\fitmath{\begin{aligned}
C_y&=U_iW_i(\pi_i y)U_i^*,\\
\beta_y&=\pi_i\lambda_K(y),\\
B_y&=W_i'(\beta_y),\\
\gamma_y&=\Omega_i(\pi_i y,\pi_i x).
\end{aligned}}\]

Thus \(A^*C_yA=\gamma_y C_y\). Define

\[\fitmath{T_y=\frac1{d_i}\operatorname{tr}(A^*B_yAB_y^*).}\]

Decompose \(B_y\) into its component along \(C_y\) and its orthogonal complement in normalized Hilbert--Schmidt space. Conjugation by \(A\) is unitary on this space and preserves the decomposition, since \(C_y\) is an eigenvector. The component along \(C_y\) contributes its squared norm after multiplication by \(\overline{\gamma_y}\), while the real part of the remaining contribution is bounded below by minus its squared norm. Therefore

\[\fitmath{\operatorname{Re}(\overline{\gamma_y}T_y)
\ge2|\langle C_y,B_y\rangle_{d_i}|^2-1.}\]

The selected coefficient is at least \(L_K(y)\) by (26). Averaging and using (25) and Jensen's inequality gives

\[\fitmath{\mathbb E_y\operatorname{Re}(\overline{\gamma_y}T_y)
\ge2F^2-1>\frac12.}\tag{31}\]

On the other hand, expand \(A\) in the full target Weyl basis:

\[\fitmath{A=\sum_\delta a_\delta W_i'(\delta),
\qquad
\sum_\delta|a_\delta|^2=1.}\]

Conjugating by \(B_y\) and using orthogonality yields

\[\fitmath{T_y=\sum_\delta|a_\delta|^2\Omega_i'(\beta_y,\delta).}\]

Because \(\lambda_K\) is a homomorphism, for each fixed \(\delta\) the function

\[\fitmath{y\longmapsto
\overline{\gamma_y}\Omega_i'(\beta_y,\delta)}\]

is a character on \(M[K]\). Its average is one if it is trivial and zero otherwise.

If the commutation factor for \(\delta=\alpha\) were wrong for even one \(y\), its contribution would vanish in this average. But \(|a_\alpha|>3/4\), leaving total squared coefficient mass less than \(7/16\). This contradicts (31).

We conclude that \(\Omega_i'(\beta_y,\alpha)=\gamma_y\) for all \(y\). Taking inverses gives the desired orientation:

\[\fitmath{\Omega_i'\bigl(\pi_i\lambda_J(x),\pi_i\lambda_K(y)\bigr)
=\Omega_i(\pi_i x,\pi_i y).}\tag{32}\]

This argument establishes equality of the commutation factors without requiring a lower bound on the separation between distinct roots of unity.

\subsection{Gluing the local label maps}

For each party \(i\), let \(\mathcal R_i\) be the subgroup of \(P(B_i)\oplus P(B_i')\) generated by all pairs

\[\fitmath{(\pi_i x,\pi_i\lambda_J(x)),
\qquad
J\in\mathcal J,\quad i\in J,\quad x\in M[J].}\]

The first projection of \(\mathcal R_i\) is surjective because \(\pi_iM=P(B_i)\) and the subgroups \(M[J]\) generate \(M\). By (32) and bicharacter multiplicativity, every two pairs in the relation satisfy

\[\fitmath{\Omega_i(u,v)=\Omega_i'(u',v')
\qquad
((u,u'),(v,v')\in\mathcal R_i).}\tag{33}\]

If \((u,0)\in\mathcal R_i\), then \(u\) commutes with the entire first projection. Nondegeneracy forces \(u=0\). The second projection is therefore injective.

Both label groups have order \(d_i^2\), so

\[\fitmath{d_i^2\le|\mathcal R_i|\le d_i^2.}\]

Both projections are isomorphisms, and \(\mathcal R_i\) is the graph of an isomorphism \(\Theta_i\). Equation (33) says that it preserves the commutation factor.

The generating condition implies \((\bigoplus_i\Theta_i)M\subseteq M'\). Lemma 3 gives equal group orders on the two sides, so this inclusion is equality.

\subsection{Lifting label isomorphisms to local unitaries}

We finish the proof by giving the lifting construction, without a field assumption on the alphabet groups.

Fix one local commutation-preserving isomorphism \(\Theta\). The target Weyl images of the source pure translation labels commute with each other. Choose a common unit eigenvector and divide each operator by its eigenvalue on this vector. Denote the resulting operators by \(\widetilde X(a)\).

Before this normalization they obeyed the group law up to scalar phases. After normalization, the common fixed vector forces every such scalar to be one. Hence

\[\fitmath{\widetilde X(a)\widetilde X(b)=\widetilde X(a+b).}\]

The same construction on the pure phase labels gives a representation \(\widetilde Z(\chi)\). Preservation of the commutation factor yields

\[\fitmath{\widetilde Z(\chi)\widetilde X(a)
=\chi(a)\widetilde X(a)\widetilde Z(\chi).}\]

Let \(v_0\) be a common fixed unit vector of the \(\widetilde Z(\chi)\). The vectors

\[\fitmath{\{\widetilde X(a)v_0:a\in B\}}\]

have distinct joint characters under the phase operators, because characters separate points of \(B\). They are orthogonal unit vectors, and their number is the local dimension. Thus

\[\fitmath{U|a\rangle=\widetilde X(a)v_0}\]

defines a unitary implementing \(\Theta\) on Weyl labels.

After all parties lift their isomorphisms, the two stabilizer label groups coincide. The ratio of their phased stabilizer representations is a character on this common label subgroup. Extend the character to the entire label group. Nondegeneracy of the global commutation pairing represents the extension by conjugation with a Pauli operator, which is a product of local operators. Applying the appropriate Pauli correction makes the phased stabilizer groups identical.

Their common fixed space is one-dimensional. The two pure states are therefore locally unitarily equivalent, completing the proof of Theorem 8.

\section{Other graphs and effective local dimensions}

\subsection{Graphs of girth at least five}

The arithmetic obstruction is not confined to a cycle.

\textbf{Corollary 12.} Let \(G\) be a finite connected nonbipartite simple graph with \(k\) vertices, minimum degree at least two, and girth at least five. Define

\[\fitmath{\Gamma_{G,N}
=N^{-k/2}\sum_{x\in R^k}
\omega_N^{\sum_{\{i,j\}\in E(G)}x_ix_j}|x\rangle.}\]

For every even \(N\ge2\), every integer \(m\ge1\), and every finite abelian subgroup code state \(T_C\) with local dimensions \(N^m\) and full-rank one-party marginals, every product of square local maps with nonzero output satisfies

\[\fitmath{F_A(\Gamma_{G,N}^m,T_C)\le1-\frac1{4k^2}.}\]

\textbf{Proof.} Also write \(G\) for the adjacency matrix. The polarization argument gives the grouped label group

\[\fitmath{M=\{(x,Gx):x\in(R^m)^k\},
\qquad
(Gx)_i=\sum_{j\in N(i)}x_j,}\]

where \(N(i)\) is the neighborhood of \(i\).

For each vertex \(i\), consider \(J_i=\{i\}\cup N(i)\). If a stabilizer label is supported on \(J_i\), fix \(j\in N(i)\) and choose \(w\in N(j)\setminus\{i\}\), possible by the minimum-degree assumption. The absence of triangles implies \(w\notin J_i\). The absence of four-cycles implies that \(w\) is adjacent to no other neighbor of \(i\). The zero phase coordinate at \(w\) therefore forces \(x_j=0\).

This holds for every \(j\in N(i)\), leaving only \(x_i\) free. Each nonzero resulting label has full support \(J_i\), so \(J_i\) is a minimal support. These subgroups generate \(M\), establishing (4).

Now consider a partywise label endomorphism preserving \(M\), with blocks \(A_i,B_i,C_i,D_i\) as before. The defining equation is

\[\fitmath{C_ix_i+D_i\sum_{j\in N(i)}x_j
=\sum_{j\in N(i)}
\left(A_jx_j+B_j\sum_{w\in N(j)}x_w\right).}\]

For a two-step path \(i-j-w\) with \(w\ne i\), the coefficient of \(x_w\) on the right is exactly \(B_j\): there are no triangles or four-cycles. The left coefficient is zero. The degree assumption permits this argument for each \(j\), so all \(B_j=0\).

It follows that all \(C_i=0\), and on each edge \(ij\),

\[\fitmath{D_i=A_j,\qquad D_j=A_i.}\]

In a connected nonbipartite graph there is an even-length walk between every two vertices: an odd cycle permits a parity change in a connecting walk. The edge identities therefore force all \(A_i,D_i\) to equal a single matrix \(A\).

Equation (5) again implies \(A+A^{\mathsf T}=I\), impossible for even \(N\). Proposition 10 and Corollary 9 give the claim, with \(k_*=k\) since \(k\ge5\).

In particular, the corollary applies to every odd cycle of length at least five.

The nonbipartite condition cannot be dropped. If a graph has bipartition \(V_1,V_2\), let \(H\) be the adjacency block from \(V_1\) to \(V_2\). Its exponent is \(x^{\mathsf T}Hy\). Positive-sign local Fourier transforms on the \(V_2\) registers give, by character orthogonality, the uniform subgroup code state with support

\[\fitmath{\{(x,-H^{\mathsf T}x):x\in R^{|V_1|}\}.}\]

If the graph has no isolated vertices, each coordinate projection of this code is surjective, and it has no nonzero codeword supported on one party. Its one-party reductions are therefore maximally mixed. In this case an exact local unitary transformation to an admissible target exists.

\subsection{Removing redundant local spaces}

For an arbitrary subgroup \(C\le\prod_iB_i\), define

\[\fitmath{H_i=\pi_iC,
\qquad
K_i=\{a:(0,\ldots,a,\ldots,0)\in C\},}\]

and the effective alphabet group

\[\fitmath{B_i^{\mathrm{eff}}=H_i/K_i.}\]

Let \(C^{\mathrm{eff}}\) be the image of \(C\) in the product of these quotient groups. The maps

\[\fitmath{V_i|a+K_i\rangle
=\frac1{\sqrt{|K_i|}}\sum_{b\in a+K_i}|b\rangle}\]

are local isometric embeddings because distinct cosets are disjoint. The kernel of the quotient map on \(C\) is \(\prod_iK_i\), so expansion of the normalized sums gives

\[\fitmath{T_C=\left(\bigotimes_iV_i\right)T_{C^{\mathrm{eff}}}.}\tag{34}\]

The compressed code projects surjectively to every effective alphabet group and has no nonzero singleton-supported word. For the latter claim, take a preimage of a word whose effective coordinates vanish outside \(i\). Its other coordinates belong to their respective \(K_j\). Subtract the corresponding singleton codewords, leaving a codeword supported only at \(i\); its remaining coordinate must belong to \(K_i\).

The compressed code consequently has maximally mixed one-party reductions, by its stabilizer description and Lemma 3. Equation (34) proves

\[\fitmath{|B_i^{\mathrm{eff}}|
=\frac{|H_i|}{|K_i|}
=\operatorname{rank}\rho_i^{T_C}.}\]

This description does not require \(K_i\) to be a direct summand of \(H_i\).

If all effective target dimensions equal \(D=N^m\), the \(99/100\) forward filtering bound continues to hold for rectangular maps into the original, possibly redundant, ambient spaces. Compose the output with \(\bigotimes_iV_i^*\). Its overlap with the compressed target is the original overlap, while its norm cannot increase. If the compression vanishes, the original overlap was zero. Otherwise normalization can only increase the squared fidelity, and the composed filters are square maps covered by Theorem 1.

\subsection{Isometric separation at unequal dimensions}

The next result concerns isometries rather than general filters. It imposes no lower bound on the effective target dimensions.

\textbf{Proposition 13.} Let \(N\ge2\) be even and \(m\ge1\). Let the source be \(X^m\), of local dimension \(D=N^m\), and let the target be any five-party finite abelian subgroup code state. After arbitrary local isometric embeddings of both states into common local spaces, their squared fidelity is at most \(99/100\).

\textbf{Proof.} Compress the target as in (34), composing its given embeddings with the compression isometries. Let the compressed local dimensions be \(d_i\), and let \(M'\) be its stabilizer label group. Write \(U_i,U_i'\) for the source and target isometries into the common spaces, and \(\xi,\eta\) for the embedded vectors.

Suppose \(F=F(\xi,\eta)>99/100\). The one-party Schmidt spectra are flat on their supports on both sides. The rank comparison in both directions gives

\[\fitmath{F\le\frac{d_i}{D}\le F^{-1}.}\tag{35}\]

On a two-party cut, the target rank is \(d_id_j/|M'[\{i,j\}]|\). Comparison with the source rank \(D^2\) gives

\[\fitmath{|M'[\{i,j\}]|\le F^{-3}<2.}\]

Thus the compressed target is 2-uniform in its effective spaces. On each consecutive triple \(J\), the projection of \(M'[J]\) to each of its parties is injective.

Extend the embedded Weyl operators by zero on the orthogonal complements of their respective images. For \(u\in M[J]\), \(v\in M'[J]\), define

\[\fitmath{\begin{aligned}
A_i(u)&=U_iW_i(\pi_i u)U_i^*,\\
B_i(v)&=U_i'W_i'(\pi_i v){U_i'}^*,\\
c_i(u,v)&=\frac{|\operatorname{tr}(A_i(u)^*B_i(v))|}
{\sqrt{Dd_i}},\\
L_J(u)&=\sum_{v\in M'[J]}\prod_{i\in J}c_i(u,v).
\end{aligned}}\]

The Frobenius norms of the two types of operators are \(\sqrt D\) and \(\sqrt{d_i}\). Orthogonality and injectivity again give \(\sum_vc_i(u,v)^2\le1\).

Form \(S_\xi(u)\) by taking the product of the source operators on \(J\) with the source stabilizer phase, and the common-space identity elsewhere. Both \(S_\xi(u)\) and its adjoint fix \(\xi\), and its operator norm is at most one. Decomposing \(\eta\) along \(\xi\) and its orthogonal complement gives the same lower bound \(2F-1\) on the absolute expectation.

Expanding the target reduction using Lemma 3, with the new trace normalizations, gives

\[\fitmath{2F-1
\le|\langle\eta,S_\xi(u)\eta\rangle|
\le\sqrt{\frac{D^3}{\prod_{i\in J}d_i}}\,L_J(u).}\]

It follows from (35) that

\[\fitmath{L_J(u)\ge(2F-1)F^{3/2}>\frac34.}\]

The common dominant label argument of Theorem 8 applies unchanged. It provides \(\lambda_J(u)\in M'[J]\) with \(c_i(u,\lambda_J(u))\ge L_J(u)\) at every party of \(J\).

For \(v=\lambda_J(u)\), the squared phase-adjusted Frobenius distance, normalized by \(D\), is

\[\fitmath{\min_{|\lambda|=1}
\frac{\|A_i(u)-\lambda B_i(v)\|_F^2}{D}
=1+\frac{d_i}{D}
-2\sqrt{\frac{d_i}{D}}\,c_i(u,v).}\]

Using (35), the distance itself is at most

\[\fitmath{\rho=\sqrt{1+F^{-1}-2(2F-1)F^2}<\frac3{10}.}\tag{36}\]

Distinct target labels have phase-adjusted distance \(\sqrt{2d_i/D}\ge\sqrt{2F}\) in this normalization.

The zero-extended operators on the same side still obey the Weyl multiplication law up to phase, since \(U_i^*U_i=I\) and \({U_i'}^*U_i'=I\). Their operator norms are at most one. Telescoping the difference between two products therefore bounds the product error by the sum of the factor errors. For \(x,y\in M[J]\), the target operators corresponding to \(\lambda_J(x)+\lambda_J(y)\) and \(\lambda_J(x+y)\) have phase-adjusted distance at most \(3\rho\) at each party. Since \(3\rho<\sqrt{2F}\), they must have the same label. Each \(\lambda_J\) is a homomorphism.

For \(i\in J\cap K\), \(x\in M[J]\), \(y\in M[K]\), let

\[\fitmath{\begin{aligned}
\gamma&=\Omega_i(\pi_i x,\pi_i y),\\
\gamma'&=\Omega_i'(\pi_i\lambda_J(x),\pi_i\lambda_K(y)).
\end{aligned}}\]

Compare the four-factor commutators consisting of the two operators and their adjoints. The scalar adjustments cancel, so their distance without further adjustment is at most \(4\rho\). The commutators are \(\gamma\Pi_i\) and \(\gamma'\Pi_i'\), where \(\Pi_i=U_iU_i^*\) and \(\Pi_i'=U_i'{U_i'}^*\). Their distance satisfies

\[\fitmath{\begin{aligned}
\frac{\|\gamma\Pi_i-\gamma'\Pi_i'\|_F^2}{D}
&=1+\frac{d_i}{D}\\
&\quad-\frac{2\operatorname{tr}(\Pi_i\Pi_i')}{D}
\operatorname{Re}(\overline\gamma\gamma').
\end{aligned}}\]

Here \(\operatorname{tr}(\Pi_i\Pi_i')=\|U_i^*U_i'\|_F^2\ge0\). If \(\operatorname{Re}(\overline\gamma\gamma')\le0\), the squared distance would be at least \(1+d_i/D\ge1+F\), contrary to \(4\rho<\sqrt{1+F}\).

For fixed \(x\), the ratio \(\overline\gamma\gamma'\) is a character of \(y\in M[K]\). A nontrivial character averages to zero and thus has some value with nonpositive real part. The contradiction just obtained shows that all these characters are trivial. The exact commutation identity (32) follows.

Construct the relation subgroups \(\mathcal R_i\) as in Theorem 8. Their first projections are surjective and their second projections injective. The order formula for a surjective homomorphism and divisibility of subgroup orders give

\[\fitmath{D^2\mid|\mathcal R_i|,
\qquad
|\mathcal R_i|\mid d_i^2.}\]

In particular, \(d_i^2/D^2\) is a positive integer. But (35) gives

\[\fitmath{1\le\frac{d_i^2}{D^2}\le F^{-2}<2.}\]

Thus \(d_i=D\) for every party. The relations now give commutation-preserving isomorphisms taking \(M\) onto \(M'\), since the two global label groups have equal order. This contradicts the even-modulus obstruction. Equality of the embedded local image spaces was never required.

\subsection{Rectangular filters with larger effective targets}

\textbf{Corollary 14.} Under the source assumptions of Proposition 13, let \(T_C\) be a five-party finite abelian subgroup code state whose effective local dimensions \(d_i\) all satisfy \(d_i\ge D=N^m\). For arbitrary local rectangular maps into the target ambient spaces with nonzero output,

\[\fitmath{F_A(X^m,T_C)\le1-\frac1{1600}.}\]

\textbf{Proof.} Suppose a filtered output has squared fidelity greater than \(1-1/1600\). Compress the target as in (34) and compose the filters with the adjoint isometries. The compressed output is nonzero, and renormalization cannot decrease the squared fidelity. Write \(\psi=X^m\), and denote the compressed normalized output and target by \(\varphi,\eta\).

For \(F=F(\varphi,\eta)\), equation (1) and

\[\fitmath{2(1-\sqrt F)=\frac{2(1-F)}{1+\sqrt F}
\le\frac{1-F}{F}}\]

give \(\partial(\varphi,\eta)<1/\sqrt{1599}\).

In the rectangular polar decompositions, extend the partial isometries to isometries \(U_i:\mathbb C^D\to\mathbb C^{d_i}\), possible because \(d_i\ge D\). Measure in the images of the positive-part eigenbases completed by bases of the orthogonal complements.

Whenever a complementary basis letter occurs, independently relabel it at that party by a uniform source letter among the \(D\) source letters. The filtered output lies in the product of the images of the isometries, so its measurement distribution \(q\) is unchanged. It is still a product reweighting of the 2-uniform source measurement distribution \(p\).

The compressed target is 1-uniform. After relabeling, its distribution \(r\) has one-coordinate probabilities

\[\fitmath{\frac1{d_i}+\frac{d_i-D}{Dd_i}=\frac1D.}\]

Thus \(r_i=p_i\). The reverse triangle inequality for amplitudes and contraction under stochastic kernels give

\[\fitmath{h(q,r)\le\partial(\varphi,\eta)
<\frac1{\sqrt{1599}}<\frac{18}{175}.}\]

The phase agreement from (21) and the small-error case of Theorem 11 yield

\[\fitmath{\left\|\varphi-\left(\bigotimes_iU_i\right)\psi\right\|_2
\le\sqrt{\frac{25}{3}}\,\partial(\varphi,\eta).}\]

Consequently,

\[\fitmath{\partial\left(\left(\bigotimes_iU_i\right)\psi,\eta\right)
<\frac{1+5/\sqrt3}{\sqrt{1599}}<\frac1{10}.}\]

Equation (1) then gives squared fidelity greater than \(99/100\) after local isometric embeddings, contradicting Proposition 13.

The distinction between this result and Proposition 13 is necessary. If arbitrary rectangular filters are allowed and the effective target dimensions can decrease without restriction, the product-state example gives an exact conversion.

\section{Sharp dependence on the number of parties}

We finish by establishing the optimal powers of \(k\) in the filtering estimates. This also distinguishes the contribution of pairwise independence from a possible artifact of the proof's truncation parameters.

For the classical setting, define \(h_i=h(p_i,q_i)\), \(h_{\max}=\max_i h_i\), and use \(D_h,d,H_0\) from Theorem 11. For the quantum setting, replace \(H_0\) by \(d_{\mathrm{LU}}(\varphi,\psi)\), \(D_h\) by \(D_{\mathrm q}\), \(h_{\max}\) by \(h_{\max}^{\mathrm q}\), and \(d\) by \(\partial(\varphi,\eta)\).

\textbf{Theorem 15.} In either setting, take the supremum of the ratio of the indicated joint or orbit distance to a nonzero comparison quantity, over all finite-dimensional instances allowed by Theorem 11 or Theorem 7. For the reference-distance comparison, include all admissible reference distributions or pure states in the supremum.

As \(k\to\infty\), the global orders of these ratios are

\[\fitmath{\Theta(k)\ \text{for }D_h,
\qquad
\Theta(k^{3/2})\ \text{for }h_{\max},
\qquad
\Theta(k)\ \text{for }d,}\]

with the corresponding quantum quantities in the quantum setting.

In the respective small-error regions

\[\fitmath{D_h<\frac{36}{175k_*},
\qquad
h_{\max}<\frac{36}{175k_*\sqrt{k}},
\qquad
d<\frac{18}{35k_*},}\]

the corresponding orders are

\[\fitmath{\Theta(\sqrt{k})\ \text{for }D_h,
\qquad
\Theta(k)\ \text{for }h_{\max},
\qquad
\Theta(\sqrt{k})\ \text{for }d.}\]

The lower bounds in the small-error regions can be realized with all three errors simultaneously arbitrarily small for each fixed number of parties in the constructions.

\textbf{Proof.} The upper bounds follow from Theorems 7 and 11 and the inequalities

\[\fitmath{D_h\le\sqrt{k}\,h_{\max},
\qquad
D_{\mathrm q}\le\sqrt{k}\,h_{\max}^{\mathrm q}.}\]

For the lower bounds, we first construct classical examples, then encode them as pure states while preserving their marginal errors and controlling their distance from the entire local unitary orbit.

\subsection{A global lower bound from a rare support face}

Let \(k=2n\), where \(n\ge4\). The coordinates are binary and divided into two blocks of size \(n\). Write \(U,V\) for the numbers of ones in the two blocks. Given these counts, choose their positions independently and uniformly within each block.

Initially let \(U,V\) be independent, identically distributed random variables with

\[\fitmath{\Pr(U=n)=\frac1{(n-1)^2},
\qquad
\Pr(U=1)=1-\frac1{(n-1)^2}.}\]

Set \(\theta=1/(n-1)\). The factorial moments are

\[\fitmath{\mathbb EU=n\theta,
\qquad
\mathbb E[U(U-1)]=n(n-1)\theta^2.}\]

Thus each bit has probability \(\theta\) of being one, and two distinct bits in a block have joint probability \(\theta^2\). Bits in different blocks are independent as well.

Define the signed measure

\[\fitmath{\nu=\delta_0-\frac{2n}{n-1}\delta_1
+\frac n{n-2}\delta_2
-\frac2{(n-1)(n-2)}\delta_n.}\]

Substituting the four support points gives

\[\fitmath{\int1\,d\nu=\int x\,d\nu=\int x(x-1)\,d\nu=0.}\tag{37}\]

Let \(\varepsilon=n^{-5}\). Modify the initial count law by setting

\[\fitmath{p=p_{\mathrm{init}}+
\varepsilon\bigl((1-\theta)\delta_1\otimes\nu
+\theta\nu\otimes\delta_n\bigr).}\]

We also use \(p\) for the induced word distribution after choosing positions uniformly.

All negative corrections lie on the original positive support. Their absolute value at any point is at most \(3\varepsilon\), whereas the least original support mass is \((n-1)^{-4}>3n^{-5}\). The modified count law is therefore nonnegative. Equation (37) preserves the first and second factorial moments of each count and the mixed moment \(\mathbb EUV\), as well as total mass. The induced word distribution remains pairwise independent.

The additive cost \(nU+V\) takes its minimum value \(n\) on the support of \(p\) exactly at

\[\fitmath{\mathcal F=\{(1,0),(0,n)\}.}\]

The two count pairs have masses \(\varepsilon(1-\theta)\) and \(\varepsilon\theta\). In particular, \(p(\mathcal F)=\varepsilon\).

Consider the positive product reweighting

\[\fitmath{q_\lambda\propto p\,e^{-\lambda(nU+V)}.}\]

For each fixed \(n\), as \(\lambda\to\infty\),

\[\fitmath{q_\lambda\longrightarrow
q_\infty=p(\,\cdot\mid\mathcal F).}\]

The joint distance is

\[\fitmath{h(p,q_\infty)^2=2-2\sqrt\varepsilon.}\tag{38}\]

The second block still has one-coordinate probability \(\theta\). In the first block, this probability becomes

\[\fitmath{\theta'=\frac{1-\theta}{n}
=\frac{n-2}{n(n-1)}.}\]

Thus \(\theta-\theta'=2/(n(n-1))\). The squared Hellinger distance between the two Bernoulli distributions is

\[\fitmath{\begin{aligned}
h^2
&=\frac{(\theta-\theta')^2}
{(\sqrt\theta+\sqrt{\theta'})^2}\\
&\quad+
\frac{(\theta-\theta')^2}
{(\sqrt{1-\theta}+\sqrt{1-\theta'})^2}\\
&=(1+o(1))n^{-3}.
\end{aligned}}\]

Only the \(n\) coordinates of the first block have nonzero limiting deviation. Hence

\[\fitmath{h_{\max}=\Theta(n^{-3/2}),
\qquad
D_h=\Theta(n^{-1}).}\tag{39}\]

Together with (38), this proves the two global marginal lower bounds.

To construct a nearby reference distribution with the original marginals, let \(s\) be supported on \(U=n\), with each second-block bit having probability \(\theta\) of being one. For example, use the initial count law for \(V\). Set

\[\fitmath{\delta=\frac2{(n-1)^2+1},
\qquad
r=(1-\delta)q_\infty+\delta s.}\]

Each first-block bit now has probability \((1-\delta)\theta'+\delta=\theta\), and the second block retains \(\theta\). Thus \(r_i=p_i\). The two mixture components have disjoint supports, giving

\[\fitmath{h(q_\infty,r)^2
=2-2\sqrt{1-\delta}
=\Theta(n^{-2}).}\tag{40}\]

This proves the global reference-distance lower bound in the limit.

For a concrete instance, \(n=4\) gives eight positive count pairs, a minimizing face of mass \(1/1024\), first-block conditional probability \(1/6\), and reference mixture mass \(1/5\).

No infinite weight is needed. For each fixed \(n\), choose a finite \(\lambda\) large enough that

\[\fitmath{h(q_\lambda,q_\infty)<n^{-3}.}\]

Contraction under marginalization and the triangle inequality change \(H_0,d,h_{\max}\) by at most \(n^{-3}\), and \(D_h\) by at most \(\sqrt{2n}\,n^{-3}\). The lower-bound orders persist for strictly positive finite weights.

The leading terms also give

\[\fitmath{kD_h\longrightarrow2,
\qquad
k^{3/2}h_{\max}\longrightarrow2^{3/2},
\qquad
kd\longrightarrow2\sqrt2.}\]

Thus this global example is outside the stated small-error regimes.

\subsection{Encoding classical instances as quantum states}

A large joint Hellinger distance alone does not establish a large distance from a local unitary orbit: local unitaries might rearrange or mix the amplitudes. We construct additional local labels that prevent this through a cut-rank comparison.

Suppose \(k\ge8\), the source \(p\) is a pairwise independent distribution on finite alphabets with rational one-coordinate probabilities, \(q\ll p\), and \(r_i=p_i\). The distribution \(q\) may here be a limit of product reweightings; actual filter implementation will be asserted only for \(q\) of the form (8).

Choose a common denominator \(M\) for the source marginal probabilities. At party \(i\), subdivide a symbol \(a\) independently and uniformly into \(Mp_i(a)\) subletters, deleting zero-probability symbols. Apply the same conditional subdivision rule to \(p,q,r\).

The refined source is uniform on \(M\) letters at every coordinate and remains pairwise independent. The joint and marginal Hellinger distances are unchanged, since the conditional refinement is the same for the compared distributions.

Write \(\widetilde p,\widetilde q,\widetilde r\) for the refined distributions and \(w\) for a refined word. Let \(\mathcal W\) be the union of their supports. Choose a subset \(\mathcal L\subseteq\mathcal W\); for events originally defined using coarse symbols, take their inverse images under refinement.

Choose a sufficiently large prime \(Q\ge\max\{k,|\mathcal W|\}\). Assign distinct labels \(c_w\in\mathbb F_Q\) to all words and select distinct evaluation points \(t_1,\ldots,t_k\in\mathbb F_Q\).

Conditional on \(w\), sample a polynomial

\[\fitmath{f_w(T)=c_wT^3+bT^2+uT+v,}\tag{41}\]

where \(u,v\) are independent and uniform in \(\mathbb F_Q\). If \(w\in\mathcal L\), set \(b=0\); otherwise choose \(b\) independently and uniformly as well. Party \(i\) receives the pair

\[\fitmath{(w_i,f_w(t_i)).}\]

For each of the three resulting joint distributions, take the nonnegative square roots of the probabilities as the amplitudes of a pure state. Denote these states by \(\Psi(p),\Psi(q),\Psi(r)\).

We establish four properties of this construction.

\textbf{Uniformity of the source.} Conditional on \(w,b\), the evaluations at any two distinct points are an invertible affine function of \((u,v)\). They are therefore independent and uniform. Combined with pairwise independence of the refined source, this makes every two-party probability distribution uniform.

To prove that the two-party density matrices have no off-diagonal entries, note that four evaluations determine the polynomial of degree at most three. The corresponding Vandermonde determinant is the product of the pairwise differences of the four evaluation points, and is nonzero. Recovering the polynomial recovers \(c_w\), hence \(w\) and the random coefficients.

The complement of any two parties has at least four parties. Two distinct complete basis words therefore cannot agree on this complement. Taking the partial trace produces no off-diagonal terms. The same diagonal structure holds for \(\Psi(q)\) and \(\Psi(r)\). In particular, \(\Psi(p)\) is 2-uniform, not merely uniform on the diagonal of its reductions.

\textbf{Implementation of the filters.} If \(q\) is obtained from \(p\) by (8), multiply the amplitude of every subdivision and evaluation label associated with the coarse letter \(a\) at party \(i\) by \(\sqrt{w_i(a)}\). These positive diagonal local filters produce \(\Psi(q)\) after normalization.

\textbf{Preservation of the comparison distances.} The conditional label mechanism is identical for all three distributions. Hence

\[\fitmath{\|\Psi(q)-\Psi(r)\|_2=h(q,r).}\]

All amplitudes are nonnegative, so the left side also equals \(\partial(\Psi(q),\Psi(r))\).

At party \(i\), each refined-letter and evaluation-value pair associated with the coarse letter \(a\) has probability

\[\fitmath{\frac{q_i(a)}{Mp_i(a)Q}}\]

in the diagonal marginal of \(\Psi(q)\). Summing the squared differences of square roots over these pairs shows that the quantum marginal deviation is exactly \(h(p_i,q_i)\). Similarly, \(\Psi(r)\) is 1-uniform because \(r_i=p_i\).

\textbf{Separation after local unitary optimization.} Choose a cut with at least four parties on either side. Each side separately determines the polynomial and the full word. Hence the complete basis words on either side are all distinct, and the positive amplitudes form a Schmidt decomposition.

Let \(N_{\mathcal L}\) be the number of refined words in \(\mathcal L\) to be encoded. Every \(w\in\mathcal L\) has only \(Q^2\) possible complete evaluation labels. Thus any unit vector \(\zeta\) supported on these complete basis words has cut rank at most \(N_{\mathcal L}Q^2\).

For \(w\notin\mathcal L\), the source has three independent uniform coefficients. Each Schmidt coefficient of the unnormalized part of \(\Psi(p)\) outside \(\mathcal L\) is at most \(Q^{-3/2}\).

Split the source into its parts inside and outside \(\mathcal L\). The overlap contribution of the first part is at most \(\sqrt{p(\mathcal L)}\). For the second part, project on one side of the cut to the Schmidt support of \(\zeta\). Its rank is at most \(N_{\mathcal L}Q^2\), so the projected norm of the second part is at most \(\sqrt{N_{\mathcal L}Q^2}\,Q^{-3/2}\).

Local unitaries preserve all Schmidt coefficients across the cut. Consequently, for every such \(\zeta\) and every choice of local unitaries,

\[\fitmath{\left|\left\langle
\zeta,\left(\bigotimes_iU_i\right)\Psi(p)
\right\rangle\right|
\le\sqrt{p(\mathcal L)}
+\sqrt{\frac{N_{\mathcal L}}Q}.}\tag{42}\]

This bound is uniform over the entire local unitary orbit.

Apply the encoding to the global construction with \(\mathcal L=\mathcal F\). Its source mass is \(n^{-5}\). Choose \(Q\) sufficiently large that the second term in (42) is at most \(n^{-2}\). Since \(\Psi(q_\infty)\) is supported on \(\mathcal L\),

\[\fitmath{\sup_{U_i}
\left|\left\langle
\Psi(q_\infty),\left(\bigotimes_iU_i\right)\Psi(p)
\right\rangle\right|
\le n^{-5/2}+n^{-2}.}\]

Therefore

\[\fitmath{d_{\mathrm{LU}}(\Psi(q_\infty),\Psi(p))
\ge\sqrt2-o(1).}\]

Use the same subdivision and label system for the finite-\(\lambda\) approximation. Then

\[\fitmath{\|\Psi(q_\lambda)-\Psi(q_\infty)\|_2
=h(q_\lambda,q_\infty)<n^{-3}.}\]

Distance to a fixed orbit is 1-Lipschitz, so the lower bound retains its order. The preserved marginal and reference errors from (39) and (40) prove all three quantum global lower bounds.

For odd \(k=2n+1\), append one independent uniform coordinate with weight one before the encoding, including it in the word \(w\) but not in the event \(\mathcal F\). The classical distances are unchanged. A sufficiently large prime \(Q\) gives the same quantum orders.

\subsection{Small errors from markers and switches}

For the small-error lower bounds, let \(k=4n\), \(n\ge2\). There are \(n\) marker bits and \(3n\) switch bits, the latter partitioned into \(n\) disjoint triples.

Fix \(n\), choose a sufficiently small positive rational number \(u\), and put

\[\fitmath{b=\frac{u^{n+2}}{n^2}.}\]

All the asymptotic error terms \(O_n\) and \(o_n\) in this construction refer to \(u\downarrow0\) at fixed \(n\).

Define a distribution \(p\) by the following seven classes of words. Each stated probability is the probability of an individual word, not the total probability of the class. Exactly the indicated bits are one, and all unspecified bits are zero.

\par\noindent\(\bullet\)\enspace All markers and the three switches of one complete triple have probability \(b^2\).\par
\par\noindent\(\bullet\)\enspace No markers and two switches from distinct triples have probability \(b^2\).\par
\par\noindent\(\bullet\)\enspace One marker and one switch have probability \(bu-b^2\).\par
\par\noindent\(\bullet\)\enspace No markers and one switch have probability \(b-(3n-2)b^2-n(bu-b^2)\).\par
\par\noindent\(\bullet\)\enspace All markers and no switches have probability \(u^2-nb^2\).\par
\par\noindent\(\bullet\)\enspace One marker and no switches have probability \(u-u^2-3n(bu-b^2)\).\par
\par\noindent\(\bullet\)\enspace The all-zero word receives the remaining mass.\par

All other words have probability zero. The respective class sizes are

\[\fitmath{n,\quad 9\binom n2,\quad 3n^2,\quad 3n,\quad 1,\quad n,\quad 1.}\]

For fixed \(n\), the listed probabilities are positive for sufficiently small \(u\), and the all-zero probability tends to one.

A fixed switch occurs in one complete-triple word, \(3n-3\) cross-triple two-switch words, \(n\) one-switch one-marker words, and one one-switch no-marker word. Its marginal is

\[\fitmath{(3n-2)b^2+n(bu-b^2)
+b-(3n-2)b^2-n(bu-b^2)=b.}\]

A fixed marker has marginal

\[\fitmath{nb^2+3n(bu-b^2)+(u^2-nb^2)
+u-u^2-3n(bu-b^2)=u.}\]

Two markers are simultaneously one with probability \(nb^2+(u^2-nb^2)=u^2\). Two switches are simultaneously on with probability \(b^2\), whether or not they belong to the same triple. A marker and a switch are simultaneously one with probability \(b^2+(bu-b^2)=bu\). Thus \(p\) is pairwise independent.

For the product reweighting, give a marker equal to one probability weight \(u\), and an enabled switch probability weight \(u/(nb)\). All other weights are one.

Each complete-triple word has unnormalized output mass

\[\fitmath{b^2u^n\left(\frac{u}{nb}\right)^3=\frac un.}\]

Each one-switch no-marker word has unnormalized output mass

\[\fitmath{\frac un+O_n(u^2).}\]

For the second, third, fifth, and sixth classes, respectively, the unnormalized masses per word are

\[\fitmath{\begin{aligned}
&\frac{u^2}{n^2},\qquad \frac{u^2(u-b)}n,\\
&u^n(u^2-nb^2),\qquad
u\bigl(u-u^2-3n(bu-b^2)\bigr).
\end{aligned}}\]

Their total contribution is \(O_n(u^2)\). The source all-zero mass is \(1-nu+O_n(u^2)\). The normalizing factor for the tilted distribution \(q\) is consequently

\[\fitmath{1+(4-n)u+O_n(u^2),}\]

and its all-zero mass is \(1-4u+O_n(u^2)\).

Every output marker has probability \(u+O_n(u^2)\) of being one. Every switch has probability

\[\fitmath{\frac{2u}{n}+O_n(u^2)}\]

of being on, receiving one leading contribution from its complete triple and one from its singleton word.

The marker Bernoulli parameters change from \(u\) to \(u+O_n(u^2)\), so their squared Hellinger deviations are \(O_n(u^3)\). The original switch parameter is \(b=o_n(u)\), so the squared switch deviations are \(2u/n+o_n(u)\). Hence

\[\fitmath{D_h^2=6u+o_n(u),
\qquad
h_{\max}^2=\frac{2u}{n}+o_n(u).}\tag{43}\]

For the joint Hellinger distance, the source's one-marker no-switch words contribute \(nu+o_n(u)\). The output complete-triple words and one-switch no-marker words contribute \(u+o_n(u)\) and \(3u+o_n(u)\), respectively. The remaining contributions are \(o_n(u)\), including the squared difference at the all-zero word. Thus

\[\fitmath{H_0^2=(n+4)u+o_n(u).}\tag{44}\]

For a reference distribution \(r\), synchronize all markers, making them all one with probability \(u\). Independently, synchronize all switches, enabling them all with probability \(b\). Then \(r_i=p_i\).

Let \(q_0\) be the output all-zero probability and \(q_A\) the probability of all markers and no switches. Because \(n\ge2\), no support word of \(q\) has all switches enabled. The Hellinger affinity with \(r\) is therefore

\[\fitmath{\sum_z\sqrt{q(z)r(z)}
=\sqrt{1-b}\left(\sqrt{(1-u)q_0}+\sqrt{u q_A}\right).}\]

Here \(q_0=1-4u+O_n(u^2)\) and \(q_A=O_n(u^{n+2})\). The affinity is \(1-5u/2+o_n(u)\), giving

\[\fitmath{d^2=5u+o_n(u).}\tag{45}\]

For every fixed \(n\), all three error quantities tend to zero with \(u\). Equations (43)--(45) prove the classical lower bounds

\[\fitmath{\frac{H_0}{D_h}=\Omega(\sqrt n),
\qquad
\frac{H_0}{h_{\max}}=\Omega(n),
\qquad
\frac{H_0}{d}=\Omega(\sqrt n)}\]

inside the respective small-error regions.

\subsection{Small-error lower bounds after local unitary optimization}

Apply the polynomial-label encoding to the marker and switch distributions. Choose the event \(\mathcal L\) consisting of the all-zero word and all words with at least one enabled switch. Then

\[\fitmath{p(\mathcal L^c)=nu+O_n(u^2),
\qquad
q(\mathcal L^c)=O_n(u^2).}\]

Project \(\Psi(q)\) onto the complete basis words associated with \(\mathcal L\) and renormalize, calling the resulting unit vector \(\zeta\). Its overlap with \(\Psi(q)\) is \(\sqrt{q(\mathcal L)}\), so

\[\fitmath{\|\Psi(q)-\zeta\|_2=O_n(u).}\]

Choose \(Q\) sufficiently large that \(\sqrt{N_{\mathcal L}/Q}\le u^2\). By (42),

\[\fitmath{\sup_{U_i}
\left|\left\langle
\zeta,\left(\bigotimes_iU_i\right)\Psi(p)
\right\rangle\right|
\le\sqrt{1-nu+O_n(u^2)}+u^2.}\]

Using the distance-overlap identity and the triangle inequality,

\[\fitmath{\begin{aligned}
d_{\mathrm{LU}}(\Psi(q),\Psi(p))
&\ge
\sqrt{2-2\sqrt{1-nu+O_n(u^2)}-2u^2}\\
&\quad-O_n(u)\\
&\ge\sqrt{nu}\,(1-o_n(1)).
\end{aligned}}\tag{46}\]

The quantum marginal errors and the distance to the 1-uniform reference \(\Psi(r)\) remain exactly the quantities in (43) and (45). This proves the three small-error lower bounds after optimization over the entire local unitary orbit.

To obtain uniform lower-bound constants along \(n\to\infty\), first choose for each \(n\) a sufficiently small positive rational \(u\) that the three errors lie in the required regimes and the relative errors of the leading terms in (43), (45), and (46) are smaller than \(1/n\). Then choose \(Q\) large enough for the number of labels and for the error requirement in (42). These choices are finite for each \(n\).

For party counts not divisible by four, append at most three independent uniform coordinates before polynomial encoding. Give them weight one and let \(\mathcal L\) depend only on the original \(4n\) coordinates. The classical distances are unchanged, and the same choice of sufficiently large \(Q\) gives the stated quantum orders.

This completes the proof of Theorem 15. The matching lower bounds concern the powers of \(k\), not optimal numerical constants.

\section{Conclusion}

For every even modulus \(N\ge2\), the five-cycle phase state and its stabilizer label code of \cite{DiaoSpectrum} give a finite-resource distinction between numerical cancellation and physical cancellation. Every ordinary spectral point agrees on the matched powers \(X^{8t}\) and \(Y^{4t}\), as does every compatible Euclidean spectral pricing system. One additional \(X\), returned unchanged, realizes an exact local unitary conversion in both directions for all \(t\).

Without a catalyst, the matched conversion has normalized squared fidelity at most \(99/100\) in either direction. The loss is independent of the modulus, the number of copies, and the success probability of the filters. The exact integer criterion shows that the loss disappears with the specified additional input copies, without changing the exact rates of \cite[Corollary E.6]{DiaoSpectrum}.

The two rigidity results explain why these statements can coexist. Product reweighting rigidity controls the distance from a filtered state to its source's local unitary orbit. Stabilizer rigidity turns sufficiently high overlap on that orbit into an exact finite-group isomorphism. For the five-cycle, the resulting algebraic condition fails precisely at the even-modulus diagonal equation. None of the three conclusions---spectral equality, catalytic equivalence, or a uniform uncatalyzed gap---alone implies the other two.
\section*{Use of generative AI}
\phantomsection\addcontentsline{toc}{section}{Use of generative AI}
Zibo Diao organized the automated investigation. OpenAI Codex developed the
mathematical arguments, wrote the verification programs and prepared the
manuscript. Gemini and Claude critiqued the mathematical draft. Codex
evaluated their comments and revised the arguments. The computational
checks cover the stated finite cases. The proofs and references await
independent human verification.


\begin{thebibliography}{99}
\bibitem{ref1}
\emph{Euclidean geometry in the asymptotic spectrum of tensors}. Version of November 24, 2026. Theorems 1.1 and 5.3.

\bibitem{ref2}
\emph{Arithmetic tensor geometry}. Version of December 11, 2026. Appendix ``The Gaussian cut formula for abelian codes,'' theorem ``Gaussian cut formula.''

\bibitem{ref3}
Bermejo-Vega and Van den Nest. arXiv:1210.3637. ``Normal Form of a Stabilizer State.''

\bibitem{ref4}
arXiv:2311.18003. CSS doubling for subsystem stabilizer codes.

\bibitem{ref5}
Van den Nest et al. arXiv:quant-ph/0411115. Local unitary and local Clifford equivalence of stabilizer states.

\bibitem{ref6}
arXiv:2610.28737v1. Local projection tests for binary stabilizer labels.

\bibitem{ref7}
arXiv:2612.11944. Minimal supports and the search for CSS representatives.

\bibitem{ref8}
Verstraete et al. arXiv:quant-ph/0105090v5. Local filtering normal forms.

\bibitem{ref9}
B{\"{u}}rgisser et al. arXiv:1711.08039v1. Tensor scaling.

\bibitem{ref10}
B{\"{u}}rgisser et al. arXiv:1804.04739. Tensor scaling.

\bibitem{ref11}
Eckstein and Nutz. arXiv:2110.06798v3. Stability in regularized optimal transport and Schr{\"{o}}dinger bridge problems.

\bibitem{ref12}
Duan et al. arXiv:2604.23461v1. Stability in regularized optimal transport and Schr{\"{o}}dinger bridge problems.

\bibitem{ref13}
Yao et al. arXiv:2604.15191v1. Stability in regularized optimal transport and Schr{\"{o}}dinger bridge problems.

\bibitem{DiaoSpectrum}
ZiBo Diao. \emph{The Tensor Spectrum of Stabilizer States and the Failure of Cancellation}. \href{https://hexagonmath.org/2612.01744v1}{Hexagon 2612.01744v1}, 2026.

\bibitem{DiaoFour}
Zibo Diao. \emph{Four-Party Stabilizer States: Unique Factorization and a Filtering Gap}. \href{https://hexagonmath.org/2612.03826v1}{Hexagon 2612.03826v1}, 2026.
\end{thebibliography}
\end{document}